\documentclass[11pt,reqno,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=1.12in,headsep=17pt]{geometry}
\usepackage{amssymb,mathtools,mathrsfs,booktabs}
\usepackage{xcolor}
\definecolor{citered}{RGB}{218,54,89}
\usepackage[colorlinks,linkcolor=blue,citecolor=citered,urlcolor=blue,
  bookmarksnumbered,bookmarksdepth=1,
  pdftitle={A basis of identities and a cocharacter formula for special Jordan algebras},
  pdfauthor={Ning Liu, Dilei Lu},
  pdfsubject={Polynomial identities and cocharacters of special Jordan algebras}]{hyperref}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\allowdisplaybreaks[2]
\newcommand{\kk}{\Bbbk}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\SJ}{\mathrm{SJ}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\Pois}{\operatorname{Pois}}
\newcommand{\Tor}{\operatorname{Tor}}
\newcommand{\Alt}{\operatorname{Alt}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\gr}{\operatorname{gr}}

\newcommand{\wt}{\operatorname{wt}}
\newcommand{\bbar}{\mathbb B}
\newcommand{\cA}{\mathcal A}

\newcommand{\cD}{\mathcal D}
\newcommand{\cF}{\mathcal F}

\newcommand{\cH}{\mathcal H}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cK}{\mathcal K}
\newcommand{\cO}{\mathcal O}
\newcommand{\cP}{\mathcal P}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\diff}{\mathrm d_{\!K}}
\newcommand{\ov}{\overline}
\newcommand{\w}{\wedge}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\cyc}{\mathrm{cyc}}
\newcommand{\biblink}[2]{{\hypersetup{urlcolor=black}\href{#1}{#2}}}

\title[Identities and cocharacters of special Jordan algebras]{A basis of identities and a cocharacter formula for~special Jordan algebras}
\author{Ning Liu}
\address{School of Mathematics, Hefei University of Technology, Hefei, Anhui 230009, China}
\email[Ning Liu]{mathliu123@outlook.com}
\author{Dilei Lu}
\address{College of Applied Science, Beijing Information Science and Technology University,\newline Beijing 100192, China}
\email[Dilei Lu]{ludyray@bistu.edu.cn}

\begin{document}

\begin{abstract}
We prove that over a field of characteristic zero every polynomial
identity of special Jordan algebras follows from commutativity, the
Jordan identity and Glennie's identity of degree eight. We also give
an explicit formula for the cocharacters of special Jordan algebras
in terms of cycle lengths and deduce a dimension formula for the
$n$-ary component of the special Jordan operad.
Both proofs use Poisson symbols for the filtration of the free
associative algebra by the number of Jordan factors. In the first
proof we use cyclic words to lift derivations arising from cubes
of commutators.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}

% Link the four parts of the introduction in the PDF outline.
\hypersetup{bookmarksdepth=2}
\subsection{Background}\label{sub:background}
The symmetrized product
\[
                     x\circ y=\frac{xy+yx}{2}
\]
in an associative algebra is commutative and satisfies the Jordan
identity $[L_x,L_{x^2}]=0$, where $L_x y=x\circ y$, $x^2=x\circ x$
and $[a,b]=ab-ba$. A commutative algebra satisfying this identity
is a Jordan algebra. It is \emph{special} if it embeds in an
associative algebra with the product~$\circ$.

Jordan, von Neumann and Wigner \cite{JNW} studied this product in
their formulation of quantum mechanics. Their classification of
finite-dimensional formally real Jordan algebras includes the simple
algebra of $3$ by $3$ Hermitian matrices over the octonions. Albert
\cite{Albert} proved that this algebra is exceptional, i.e., it is
not special.

Throughout the paper the ground field $\kk$ has characteristic zero.
Let $J(V)$ and $T=T(V)$ be the free Jordan algebra and the tensor
algebra on a vector space $V$, respectively. The Jordan subalgebra
$A=\SJ(V)$ of $T$ generated by $V$ is the free special Jordan algebra
on $V$. Expanding the Jordan products defines the map
\[
                 \pi_V:J(V)\longrightarrow T(V),\qquad \im\pi_V=A .
\]
By the universal property of $T(V)$, the kernel $K(V)=\ker\pi_V$
consists of all identities of special Jordan algebras, called
\emph{special identities} or $s$-identities. We give generators for
this kernel and a character formula for the multilinear components
of the image.

Shirshov \cite{Shir} proved that the free Jordan algebra on two
generators is special. Together with Cohn's theorem on its homomorphic
images \cite[Theorem~5.2]{Cohn}, this gives the Shirshov--Cohn theorem
that every two-generated Jordan algebra is special. In particular,
$K(\kk^2)=0$.

The distinction between speciality and the validity of all special
identities arises already for three generators. Cohn \cite[\S6]{Cohn}
showed that the quotient of $\SJ(x,y,z)$ by the Jordan ideal generated
by $x^2-y^2$ is exceptional. This quotient satisfies all special
identities, since polynomial identities pass to homomorphic images.
Albert and Paige \cite{AP} proved that the Albert algebra is not a
homomorphic image of any special Jordan algebra. As the Albert algebra
is generated by three elements \cite[p.~112]{Taste}, it is a quotient
of $J(\mathbb R^3)$. Hence $K(\mathbb R^3)\ne0$ \cite[p.~47]{Gl}.
The same holds over $\kk$ since the expansion map on three generators
is defined over $\QQ$ and kernels commute with extension of scalars.

Macdonald \cite{Mac} proved that a special identity in three variables
which is linear in one of them follows from the Jordan axioms.
Glennie \cite[Theorem~2 and \S2]{Gl} proved that the least degree of
a nonzero special identity in three variables is eight. His identities
$G_8$ and $G_9$ of degrees eight and nine both fail in the Albert
algebra. In characteristic zero they generate the same $T$-ideal
\cite[\S10]{Mc}. For another construction using Jordan operators
see Thedy \cite{Thedy} and McCrimmon \cite{Mc87}.

By Zel'manov's structure theory \cite{MZ,Zel}, every semiprimitive
Jordan algebra satisfying $G_8$ is special. McCrimmon
\cite[pp.~112--113]{Taste} applied this result to the free Jordan
algebra on infinitely many generators. In its quotient by the
$T$-ideal generated by $G_8$, the image of each special identity
lies in the Jacobson radical.

Sverchkov \cite{Sv10} obtained a family of commutator $s$-identities
from Shestakov's form of $G_8$. He subsequently proved that every
special identity in three variables, of arbitrary degree, is a
consequence of $G_8$ \cite[Theorem~4]{Sv}. Polarization alone does
not remove the restriction on the number of variables, since a
multilinear polynomial alternating in four arguments vanishes
whenever these arguments lie in a three-dimensional subspace.
Does $G_8$ generate the full $T$-ideal of special identities?

For $V=\kk^n$ let $M[n]$ be the multilinear part of $M$ in the
standard basis. Permuting the variables of multilinear Jordan
polynomials gives an $\mathfrak S_n$-action on $J[n]$ preserving the
subspace $K[n]$ of special identities. The character $\chi_n$ of
$J[n]/K[n]$ is called the \emph{$n$th cocharacter} of special Jordan
algebras. Expansion identifies the quotient with $\SJ(n)=A[n]$, the
$n$-ary component of the special Jordan operad. Thus $\SJ(n)$ is a
submodule of the regular representation $T[n]$.

Word reversal fixes every element of $A$. Denote by $T_+^+$ the
fixed subspace of the augmentation ideal of $T$. By Cohn's reversible
theorem \cite[Theorems~4.1 and~4.2]{Cohn}, $T_+^+$ is generated
under $\circ$ by the letters and the tetrads $abcd+dcba$ on four
distinct letters. In particular, $A=T_+^+$ for at most three
generators. On four distinct letters the alternating sum of the
$24$ words belongs to $T_+^+$ but lies outside $A$. Indeed, each
Jordan monomial on these letters contains a product of two letters,
so its alternating projection is zero.

Kashuba and Mathieu \cite{KM} call $T_+^+/A$ the space of
\emph{missing tetrads}. The expansion map gives the exact sequence
of $\mathfrak S_n$-modules
\[
   0\longrightarrow K[n]\longrightarrow J[n]\xrightarrow{\ \pi_V\ }
      T_+^+[n]\longrightarrow (T_+^+/A)[n]\longrightarrow0 .
\]
They proved that the actions on $K[n]$ and $(T_+^+/A)[n]$ extend
to $\mathfrak S_{n+1}$ and determined the decomposition of the space
of multilinear missing tetrads through degree seven.

For early computations of multilinear dimensions see Glennie
\cite{Gl70}. Robbins \cite[Theorems~3(iv) and~8]{Robbins} gave a
recursion for the homogeneous components of $A$ and a criterion
for membership in the span of left-normed products. In degree four
the left-normed products on distinct letters span a space of dimension
$9$, whereas $\dim\SJ(4)=11$ \cite[\S1]{MS}. Mashurov and Sartayev
\cite[Theorem~A]{MS} constructed a projection of the group algebra
onto $\SJ(n)$ for every $n$.

Kashuba and Mathieu \cite{KM} also conjectured a formula for the
character of the free Jordan algebra $J(V)$. Dotsenko and Hentzel
\cite[Propositions~4.2 and~4.4]{DH} calculated the characters of
$J[n]$ through degree ten and showed that the conjecture fails in
degree nineteen on two generators. Comparing these decompositions
with those of $\SJ(n)$, Mashurov and Sartayev \cite[\S6.4]{MS}
obtained $K[n]=0$ for $n\le7$ and one copy of the representation
of shape $(3,3,2)$ for $K[8]$. They found that $K[9]$ and $K[10]$
have dimensions $1188$ and $24145$, respectively. The space of new
identities in degree $n$ is the quotient of $K[n]$ by the subspace
spanned by the consequences of lower-degree identities under
multiplication and substitution.

\subsection{Main results}\label{sub:results}
We use Shestakov's form of Glennie's identity of multidegree
$(3,3,2)$ \cite[\S13]{Mc}. With operators composed from right to
left, set
\begin{equation}\label{eq:gl}
\begin{aligned}
 U_x&=2L_x^2-L_{x^2}, & D_{x,y}&=4[L_x,L_y],\\
 V_{x,y}&=4U_{x\circ y}-2U_xU_y-2U_yU_x,&
 C_{x,y}&=D_{x,y}^3+3D_{x,y}V_{x,y},\\
 G_8(x,y,z)&=C_{x,y}(z^2)-2z\circ C_{x,y}(z).
\end{aligned}
\end{equation}
In an associative algebra, setting $q=[x,y]$ gives
\[
       U_xz=xzx,\qquad D_{x,y}z=[q,z],\qquad V_{x,y}z=qzq .
\]
Indeed, expanding $4U_{x\circ y}z=(xy+yx)z(xy+yx)$ and subtracting
$2xyzyx+2yxzxy$ gives $qzq$. If $\ell$ and $\rho$ denote left and
right multiplication by $q$, respectively, then
\[
 C_{x,y}=(\ell-\rho)^3+3(\ell-\rho)\ell\rho=\ell^3-\rho^3 .
\]
Thus $C_{x,y}$ is the derivation $z\mapsto[q^3,z]$ and $G_8(x,y,z)=0$.

\begin{thm}[Special identities]\label{thm:main}
The $T$-ideal of special identities is generated by $G_8$. More precisely,
for every $V$ we have
\[
              \ker(J(V)\longrightarrow\SJ(V))=\langle G_8\rangle_T(V).
\]
\end{thm}

The right hand side is the Jordan ideal generated by the values
$G_8(a,b,c)$ for $a,b,c\in J(V)$. Thus every polynomial identity of
special Jordan algebras follows from commutativity, the Jordan
identity and $G_8=0$. Equivalently, the operad of special
Jordan operations is the quotient of the Jordan operad by the complete
polarization of $G_8$.

Jordan words have positive degree and $T$ contains the empty word.
In the unital case the relation $1\circ a=a$ reduces each identity
to a polynomial with zero constant term. Evaluation in the unital
tensor algebra then places this polynomial in $K(V)$.

In characteristic zero it suffices to consider multilinear identities.
Independent scaling of the generators separates the multihomogeneous
components. Complete polarization followed by identification of the
corresponding variables multiplies each component by a product of
factorials. This argument also applies to the quotients below.

Our second result concerns the quotient $J[n]/K[n]\simeq\SJ(n)$.
For $\lambda=(1^{m_1}2^{m_2}\cdots)\vdash n$ let $\chi_n(\lambda)$
denote the value of the $n$th cocharacter on permutations of cycle
type $\lambda$. Set
\[
 p_\lambda=\prod_i p_i^{m_i},\qquad z_\lambda=\prod_i i^{m_i}m_i!,
 \qquad \varepsilon_\lambda=(-1)^{n-\ell(\lambda)},
\]
where $p_i$ are the power sums. The Frobenius characteristic of $\SJ(n)$ is
\[
       \ch\SJ(n)=\sum_{\lambda\vdash n}\chi_n(\lambda)\frac{p_\lambda}{z_\lambda}.
\]
Let $\rho_n=(2^{\lfloor n/2\rfloor},1^{n\bmod2})$
be the cycle type of reversal. Put
\begin{equation}\label{eq:cycleproduct}
 \begin{gathered}
 M_i(t)=\sum_{d\mid i}\mu(d)t^{2i-2i/d},\qquad
 B_i(t)=1+(-t)^i+t^{2i},\\
 P_\lambda(t)=\prod_{i\ge1}\prod_{j=0}^{m_i-1}
                      \frac{M_i(t)+ij\,t^{2i}}{B_i(t)} .
 \end{gathered}
\end{equation}
Here $\mu$ is the M\"obius function. We expand at $t=0$ and take
coefficients of negative degree to be zero.

\begin{thm}[Cocharacter formula]\label{thm:character}
For $n\ge1$ the Frobenius characteristic of $\SJ(n)$ is
\begin{equation}\label{eq:chA}
 \ch\SJ(n)=\frac{p_1^n+p_{\rho_n}}2
    -\sum_{\lambda\vdash n}
        \varepsilon_\lambda\,\frac{p_\lambda}{z_\lambda}
             [t^{n-4}]\frac{P_\lambda(t)}{1-t^4}.
\end{equation}
\end{thm}

Thus $\chi_n(\lambda)=z_\lambda[p_\lambda]\ch\SJ(n)$. In particular,
$a_n=\dim\SJ(n)=\chi_n(1^n)=n![p_1^n]\ch\SJ(n)$.
We have $a_1=1$.
For $n\ge2$, using $M_1(t)=1$ and $B_1(t)=1-t+t^2$ and cancelling
the factor $1+t^2$ against $1-t^4$ in \eqref{eq:chA}, we obtain
\begin{equation}\label{eq:astar}
        a_n=\frac{n!}{2}-[t^{n-4}]
        \frac{\prod_{j=2}^{n-1}(1+jt^2)}
             {(1-t^2)(1-t+t^2)^n}.
\end{equation}

Using Robbins' recursion \cite{Robbins}, Mashurov and Sartayev
\cite[Theorem~B]{MS} express the multiplicity of each irreducible
$\mathfrak S_n$-module in $\SJ(n)$ as the rank of a group algebra
element acting on that module. Their result determines both the
cocharacter and the dimension in every degree. Using a recursion for
the row spaces, they computed the decompositions through degree twelve
\cite[Proposition~5.3, \S6 and Appendix~C]{MS}.
Theorem~\ref{thm:character} gives an explicit expression in terms of
cycle lengths, with \eqref{eq:astar} as its specialization at the
identity.

For a fixed $d$-dimensional space $V$, the dimension of the entire
degree $n$ component of $\SJ(V)$ is obtained by putting $p_i=d$ for
all $i$ in \eqref{eq:chA}. Indeed by polarization this component is
$(\SJ(n)\otimes V^{\otimes n})_{\mathfrak S_n}$, and a permutation
of type $\lambda$ has trace $d^{\ell(\lambda)}$ on $V^{\otimes n}$.

The sum over partitions in \eqref{eq:chA} is the Frobenius
characteristic of $(T_+^+/A)[n]$. In degree four, with $e_4$
denoting the elementary symmetric function,
\[
                    \ch\SJ(4)=(p_1^4+p_2^2)/2-e_4 .
\]
Thus the class of the alternating sum in \S\ref{sub:background}
spans $(T_+^+/A)[4]$. In degree eight the space of missing tetrads
has dimension $8!/2-19047=1113$, whereas the kernel of $\pi_V$ on
multilinear polynomials has dimension $19089-19047=42$.

\subsection{Outline of the proofs}\label{sub:outline}
Both proofs use the Jordan filtration studied by Shestakov and
Sverchkov.\footnote{Shestakov described this filtration in his report
on their joint work at \biblink{https://www.math.bas.bg/algebra/tcrt2021/pdf/Abstract_Shestakov.pdf}{\emph{Trends in Combinatorial Ring Theory}} (Sofia, 2021).}
The term $\cF_rT$ of length $r$ is spanned by products
of at most $r$ elements of $A$. Since $ab+ba=2a\circ b\in A$,
these elements anticommute in $G=\gr_{\cF}T$. The identity
\[
       [a\circ b,c]+[b\circ c,a]+[c\circ a,b]=0
\]
gives quadratic relations in $\Lambda A$. The resulting quotient
$E$ maps onto $G$.

The substitution $x_i=s_i+t^{-1}y_i$ in a deformation of a Poisson
superalgebra associates a symbol to each product of $r$ Jordan
factors. The symbol is the coefficient of $t^{-r}$, where $s_i$
is even and $y_i$ is odd. In particular, the symbols of $x_i$ and
$x_i\circ x_j$ are $y_i$ and $s_i y_j+s_j y_i$, respectively.
We describe the image of the symbol map in terms of closed forms
and Lie words. Its kernel $T_2$ on $E_2$ is spanned by
\[
                        x\w [x,y]^2,\qquad x,y\in A.
\]
The kernel on $E_3$ is $T_2\w A$. For $r\ge4$ the symbol map
identifies both $E_r$ and $G_r$ with the space of symbols of length $r$.

\emph{Special identities.}
Our approach to Theorem~\ref{thm:main} was motivated by the work of
Dotsenko, Petukhov, Wang and Zhang \cite{DPWZ} on identities of
polynomial vector fields on the line. Let $m:S^2 A\to A$ denote
multiplication. Splitting each monomial at the root and evaluating
its two branches in $A$ identifies $\Delta=K/(K\circ J)$ with
$\ker m$ modulo the linearized Jordan identity at the root.
By induction on the ordinary degree it suffices to prove that
the images of the substitutions of $G_8$ span $\Delta$.

Let $S_r=\Tor^E_3(\kk,\kk)_r$. Lifting Koszul boundaries from the
space of symbols gives $S_r=0$ for $r\ge5$. Lifting bar cycles then
yields $E\simeq G$ and a surjection $S_4\to\Delta$. Each class in
$S_4$ has a representative in $T_2\otimes S^2 A$. The reduction to
$T_2$ uses the polarization of the cubic commutator on powers of
$x$ to express $(\ad x)^{2k+1}y$ for all $k\ge1$.

For $q=[x,y]$ the commutator map sends $x\w q^2$ to $[x,q^2]$.
Let $\tr:T\to T/[T,T]$ denote the projection onto cyclic words,
where $[T,T]$ is the linear span of commutators. The cube of $q$
in Glennie's identity arises from the equalities
\[
              y\circ[x,q^2]=[x,y\circ q^2]-q^3,\qquad
              \tr(y\circ[x,q^2])=-\tr(q^3).
\]
In $\widehat A=J/(K\circ J+\langle G_8\rangle_T)$ the operator
$C_{x,y}$ of \eqref{eq:gl} is a derivation lifting the action of
$q^3$ on $A$ by commutators. Since the kernel of $\widehat A\to A$
annihilates $\widehat A$, two derivations inducing the same action
on $A$ agree on products.

The lifted derivations must respect the relations among the skew
elements $[x,q^2]$ and $a\circ[x,q^2]$ for $a,x,y\in A$. For a
multilinear relation let $u$ be the value of the corresponding sum
of derivations at a new letter $x_j$. We cut the cyclic word at
a prescribed letter $x_i$ of the relation. Repeated use of
$\tr((a\circ b)h)=\tr(a(b\circ h))$ along the path to $x_i$ produces
an error skew in $x_i,x_j$. The cut gives the same skew symmetry
for the remaining term. Thus $(i\,j)u=-u$ for every $i\ne j$.
It follows that $u$ is alternating and hence zero by commutativity.
The derivation rule then gives the required vanishing at the root.

\emph{The cocharacter formula.}
For Theorem~\ref{thm:character} only the symbols of length $r\ge4$
are needed. Reversal acts on $G_r$ by $(-1)^{\binom r2}$, so its
fixed part in positive degree consists of $A$ and the components of
lengths $4,5,8,9,\ldots$. The Witt formula for the Lie factors gives
$\varepsilon_\lambda[t^{n-r}]P_\lambda(t)/(1+t)$ for the trace of
a permutation of type $\lambda$ on $G_r[n]$ for $r\ge4$.
The two consecutive lengths in each period of four account for
the denominator in \eqref{eq:chA}, since
\[
     \frac{1}{1+t}\sum_{j\ge1}(t^{4j}+t^{4j+1})=\frac{t^4}{1-t^4}.
\]

\smallskip
\noindent\textbf{Methodology.}
We chose to investigate whether $G_8$ generates all special identities
and directed the search for a proof independent of both computer
calculations and the cocharacter formula. We used Codex and
GPT~6.3 Astra (OpenAI) to derive the cocharacter formula and develop
the proofs of Theorems~\ref{thm:main} and~\ref{thm:character}.
The same tools assisted with the literature search, drafted the
manuscript and bibliography, and reviewed the proofs. They also
generated Python and C++ code for exploratory calculations and Lean
code to check parts of an earlier argument. Neither proof relies on
these checks or on external data. Both authors verified key steps
in the argument and take responsibility for the paper.

\subsection{Organization of the paper}\label{sub:organization}
Section~\ref{sec:root} introduces the Jordan filtration and reduces
the problem of identities to the third homology of $E$.
Sections~\ref{sec:symbol} and~\ref{sec:inverse} determine the image
and kernel of the symbol map, respectively.
Section~\ref{sec:tor} describes the cycles used in the proof of
Theorem~\ref{thm:main}, which is completed in Section~\ref{sec:trace}.
Section~\ref{sec:character} proves Theorem~\ref{thm:character} using
only \S\ref{sub:filtration} and Sections~\ref{sec:symbol}
and~\ref{sec:inverse}.

\hypersetup{bookmarksdepth=1}
\section{Relations at the root of a Jordan word}\label{sec:root}

Given an identity, split each monomial at the root and evaluate the
two branches in $A$. We first describe the relations which disappear
under this operation. We then use the bar complex of the Jordan
filtration to describe the remaining relations in terms of its third homology.

\subsection{Root splitting}
Let $C$ be the free commutative nonassociative algebra on $V$ and
let $N=\ker(C\to A)$. A monomial of degree at least two is an
unordered pair of rooted binary trees. Write $c_{\rm rt}$ for the
composite
\[
              C_{\ge2}\simeq S^2 C\longrightarrow S^2 A .
\]
We use $a\odot b=(a\otimes b+b\otimes a)/2$ to identify a symmetric
product with a symmetric tensor. Let $m:S^2 A\to A$ be multiplication.
Linearizing $[L_x,L_{x^2}]u=0$ in $x$ leads to the quotient
\begin{equation}\label{eq:delta}
 \Delta=\ker m\ \bigg/\!
 \left\langle\sum_{\cyc(a,b,c)}
  \big(((a\circ b)\circ u)\odot c-(a\circ b)\odot(c\circ u)\big)
                         \right\rangle .
\end{equation}
The arguments in a span such as this one range over $A$.

\begin{lem}[Root splitting]\label{lem:root}
The map $c_{\rm rt}$ takes $N$ onto $\ker m$ and induces an isomorphism
\begin{equation}\label{eq:rootquot}
             K/(K\circ J)\simeq\Delta ,
\end{equation}
where $K\circ J$ is the linear span of the products $h\circ u$ with
$h\in K$ and $u\in J$. If the root splittings of the substitutions
of $G_8$ span $\Delta$, then Theorem~\ref{thm:main} holds.
\end{lem}
\begin{proof}
Write $J_0=\ker(C\to J)$. By the description of $C_{\ge2}$ we have
$\ker c_{\rm rt}=C\circ N$. Since $mc_{\rm rt}$ is evaluation and
$c_{\rm rt}$ is onto, $c_{\rm rt}N=\ker m$. An occurrence of the
Jordan relation strictly below the root gives zero under $c_{\rm rt}$.
At the root its linearization gives the denominator in
\eqref{eq:delta}, up to a nonzero scalar. Conversely, every choice of
the four arguments lifts to $C$. Thus
\[
          \Delta=N/(J_0+C\circ N)=K/(K\circ J).
\]
For an identity of degree $n$, subtract a linear combination of the
indicated substitutions with the same image in $\Delta$. We may take
the degree $n$ part of this equality. Each remaining product has a
factor in $K$ of degree less than $n$. Induction proves the assertion.
\end{proof}

In particular, if $\Delta$ vanishes below degree $n$, so does $K$,
and $K[n]\simeq\Delta[n]$. We also write $c_{\rm rt}$ for the map on
$K$ with values in $\Delta$. It commutes with substitution at the
leaves since the splitting leaves the root unchanged.

\subsection{The Jordan filtration and cyclic words}\label{sub:filtration}
Let $\cF_rT$ be the span of products of at most $r$ elements of $A$
and set $G=\gr_{\cF}T$.
In $G$ two factors from $A$ anticommute since $ab+ba=2a\circ b\in A$.
Also $[a\circ b,c]+[b\circ c,a]+[c\circ a,b]=0$. These two observations
give a surjection $E\to G$, where
\begin{equation}\label{eq:R}
\begin{gathered}
 r(a,b,c)=(a\circ b)\w c+(b\circ c)\w a+(c\circ a)\w b,\qquad
 R=\langle r(a,b,c):a,b,c\in A\rangle,\\
 F=\Lambda A,\qquad I=(R)\subset F,\qquad E=F/I .
\end{gathered}
\end{equation}
We call $r$ the \emph{length} or \emph{weight}. It counts factors from
$A$, whereas the ordinary degree counts letters from $V$.
For instance $v=[[x,y],z]=D_{x,y}z$ has degree three and length one.
The relations $r(a,b,c)$ all have length two, however large the
degrees of $a,b,c$ may be. Already $r(x,x,x)=3x^2\w x$ says that
$x^2$ and $x$ commute in $T$.

Write $D=[A,A]\subset T$ for the linear span of commutators. The
following description is related to Kashuba and Mathieu's study of
cyclicity for the special Jordan operad \cite{KM}. We give the argument
since we will again cut cyclic words in Section~\ref{sec:trace}.

\begin{lem}\label{lem:D}
The map $a\w b\mapsto[a,b]$ identifies $E_2$ with $D$. The map
$E\to G$ is an isomorphism in lengths zero, one and two. For
$a_n=\dim A[n]$ we have
\[
                    \dim D[n]=(n-1)a_{n-1}\qquad(n\ge2).
\]
\end{lem}
\begin{proof}
In $E_2$ the relations \eqref{eq:R} read
\begin{equation}\label{eq:split}
           (a\circ b)\w c=a\w(b\circ c)+b\w(a\circ c).
\end{equation}
Splitting the first factor repeatedly gives a sum $\sum_i x_i\w h_i$
in the multilinear part, where $h_i$ uses all the letters except $x_i$.
Suppose $\sum_i[x_i,h_i]=0$. Then $\sum_i x_i h_i$ is invariant under
the rotation moving the first letter to the end. The representative
of a multilinear cyclic word beginning with a given letter is unique.
Thus any one $h_o$ determines all the $h_i$.

Conversely, write $h_o$ as a linear combination of Jordan trees and
attach the leaf $o$ at the output of each tree. On taking $i$ as the
output, the resulting expression is $h_i$. Indeed moving past one
vertex preserves the cyclic word by
$\tr((a\circ b)c)=\tr(a(b\circ c))$. In particular $\tr(x_i h_i)=\tr(x_o h_o)$. Since $x_i$ occurs
once, this equality determines the entire word polynomial $h_i$.
Thus the sum of the $x_i h_i$ is invariant under rotation, giving
$\sum_i[x_i,h_i]=0$ for every $h_o$. At each trivalent vertex take
$r$ on the three incoming branches and sum over the vertices. The two
orientations of an internal edge cancel, leaving $\sum_i h_i\w x_i$.
For two leaves this sum is zero by antisymmetry. Hence all the
dependencies come from $R$. Their space in the direct sum of the $n$
copies of $A[n-1]$ has dimension $a_{n-1}$.

Word reversal fixes $A$ and negates $D$. The decomposition
$ab=a\circ b+[a,b]/2$ gives $\cF_2T=\cF_1T\oplus D$.
In particular the length-two symbol of $[a,b]$ is twice that of $ab$.
This proves the assertions about $G$.
\end{proof}

\subsection{The bar complex}
For an augmented associative algebra $P$ write
$\bbar_j(P)=P_+^{\otimes j}$ for the reduced bar complex on the
augmentation ideal. Its differential $\partial$ merges consecutive
factors with alternating signs, starting with a plus sign. Thus
$\partial(a|b|c)=ab|c-a|bc$. For $F,E,G$ the internal length of a tensor is the sum of the
lengths of its entries. For $T$ we use the tensor product filtration.
Its associated graded complex is $\bbar_\bullet(G)$.
Write
\[
 S_r=H_3(\bbar_\bullet(E))_r=\Tor^E_3(\kk,\kk)_r
\]
for the part of internal length $r$ in the third homology of $E$.
We will express $S_r$ for $r\ge4$ in terms of the dependencies
among the relations $r(a,b,c)$.

\begin{lem}\label{lem:bar3}
If $v\in A^{\otimes3}\subset\bbar_3(T)$ and $\partial v\in S^2 A$,
then $\partial v$ is zero in $\Delta$.
\end{lem}
\begin{proof}
Interchanging the first and last factors of $v$ interchanges the
outputs of its boundary, reverses the words in both outputs and
changes the sign. The first two operations together fix $\partial v$.
We may therefore take $v$ antisymmetric in the first and last positions.
Projecting the first two entries to $\Lambda^2 A$ gives
\[
      a|b|c-c|b|a\longmapsto (a\w b)\otimes c-(c\w b)\otimes a .
\]
It is injective since a vector fixed by $(1\,2)$ and negated by
$(1\,3)$ is zero by the braid relation. The two spaces have the same
dimension on any finite-dimensional subspace of $A$, so the projection
is an isomorphism. The length $(2,1)$ part of the boundary vanishes.
By Lemma~\ref{lem:D} the projection of $v$ thus lies in $R\otimes A$.

Project the two factors of the boundary onto their reversal-fixed parts
and symmetrize. In the above coordinates the resulting map is
\[
       (a\w b)\otimes c\longmapsto
       2\big((a\circ c)\odot b-(b\circ c)\odot a\big).
\]
Indeed both sides on $a|b|c-c|b|a$ give
$2((a\circ b)\odot c-(b\circ c)\odot a)$. On $r(a,b,c)\otimes u$
we obtain twice the relation in \eqref{eq:delta}.
\end{proof}

\subsection{A presentation in length four}
The Koszul resolution of $\kk$ over $F=\Lambda A$ has terms
$F\otimes S^i A$. For coefficients in a right $F$-module the
differential is
\begin{equation}\label{eq:kdiff}
 d(v\otimes a_1\cdots a_i)=
 \sum_{j=1}^i (v\w a_j)\otimes a_1\cdots\widehat a_j\cdots a_i .
\end{equation}
We omit $\odot$ in the symmetric factors when there is no ambiguity.
Tensoring the one-generator resolutions with the exterior signs gives
this formula, with the usual factorial change from divided to symmetric
powers. For arbitrary $A$ take the union over finite-dimensional
subspaces.

Put
\[
 Z=\ker(d:E_2\otimes S^2A\longrightarrow E_3\otimes A),\qquad
 H=d(A\otimes S^3 A).
\]
Given $t=\sum_i u_i\w v_i$ and $s=\sum_j w_j\w z_j$ in $R$, put
\begin{align}
 J(t,s)=\sum_{i,j}\big(& (u_i\w w_j)\otimes v_i z_j
                         -(u_i\w z_j)\otimes v_i w_j\notag\\
                       &-(v_i\w w_j)\otimes u_i z_j
                         +(v_i\w z_j)\otimes u_i w_j\big).
                                                        \label{eq:Jprime}
\end{align}
The two exterior pairs are alternated separately. In particular the
formula is independent of the expressions for $t,s$. Write $\cJ$ for
the span of the $J(t,s)$.

\begin{prop}\label{prop:coords}
There are natural isomorphisms
\begin{equation}\label{eq:Kcoords}
 S_4\simeq Z/(H+\cJ),\qquad
 S_r\simeq\Tor_2^F(E,\kk)_r\quad(r\ge5).
\end{equation}
\end{prop}
\begin{proof}
Let $C_\bullet=\ker(\bbar(F)\to\bbar(E))$ and let $I_j=I\cap F_j$.
Since $\Tor_i^F(\kk,\kk)$ is concentrated in length $i$, the
connecting map identifies $S_r$ with $H_2(C_\bullet)_r$ for $r\ge4$.
Write $N_r=\ker(R\otimes F_{r-2}\to I_r)$. In particular a class is represented by the boundary over $F$ of a
lift of a three-cycle over $E$. We claim that sending $t\otimes u$
to $t|u$ on sums with zero product gives
\begin{equation}\label{eq:quot}
 S_r\simeq\frac{N_r}{N_{r-1}\w A+
        \langle t\otimes sh-s\otimes th:t,s\in R,\ h\in F_{r-4}\rangle}.
\end{equation}

\emph{Moving the bar.}
Modulo $\partial C_3$ we have $ab|c=a|bc$ if the three entries
are of positive length and one belongs to $I$. Move all factors
following $t\in R$ to the right of the bar. For a relation on the
right we have $a|tb\sim at|b=ta|b\sim t|ab$ when $b$ has positive
length. To handle $a|t$ write $a=a_1a_2$ on monomials, possible since
$r\ge4$, and start with $a_1|a_2t$. These moves use that $t$ has even
length. They give surjectivity.

Conversely, on the two summands of $C_2$ use the rules
\[
  \Big(\sum_i t_i a_i\Big)|v\longmapsto\sum_i t_i\otimes a_i v,
 \qquad
  u|\Big(\sum_j s_j b_j\Big)\longmapsto\sum_j s_j\otimes u b_j .
\]
Changing a decomposition introduces a shorter dependence times a
positive-length factor. On the right we can move $u$ past the $b_j$
with a common sign by homogeneity. The change thus belongs to
$N_{r-1}\w A$. On $I\otimes I$ the difference is a sum of the other
relations in \eqref{eq:quot}. The rules agree on $ab|c$ and $a|bc$ when $a$ or $c$ is in $I$
by associativity. If $b=th$, both give $t\otimes ahc$ after moving
$t$ past $a$. Conversely, for $\sum_i t_i\otimes h_i\in N_{r-1}$,
\[
 \sum_i t_i|h_i a\sim\sum_i t_i h_i|a=0.
\]
The other relations vanish by moving $s$ across the bar, with the
same argument as for $a|t$ if $h=1$. The map to $C_1$ is multiplication. This proves the
claim.

\emph{The Koszul differential.}
The presentation $R\otimes F\to I$ is minimal, since $R$ consists of
the relations of least length and generates $I$. The exact sequences
for this presentation and for $I\to F\to E$ give
\[
 N_r/(N_{r-1}\w A)\simeq\Tor_1^F(I,\kk)_r\simeq\Tor_2^F(E,\kk)_r .
\]
For $r>4$ the second type of relation in \eqref{eq:quot} already
has a positive-length factor $h$, proving the result in these lengths.

In length four the connecting map for $I\to F\to E$ sends a cycle
in $Z$ to the differential of a lift to $F_2\otimes S^2 A$. It gives
\begin{equation}\label{eq:connect}
 Z/H\simeq
 \frac{\ker(I_3\otimes A\longrightarrow I_4)}{d(R\otimes S^2 A)}
 \simeq\frac{N_4}{N_3\w A}.
\end{equation}
For the second identification, $(t\w u)\otimes v$ corresponds to
$t\otimes(u\w v)$. Changing an expression for $t\w u$ gives
$N_3\w A$, and the denominator on the left imposes antisymmetry in
$u,v$. For \eqref{eq:Jprime} the differential of the displayed lift is
\[
 -2\sum_j\big((t\w w_j)\otimes z_j-(t\w z_j)\otimes w_j\big)
 +2\sum_i\big((s\w u_i)\otimes v_i-(s\w v_i)\otimes u_i\big).
\]
It belongs to $I_3\otimes A$ and corresponds to
$-4(t\otimes s-s\otimes t)$. Hence $J(t,s)$ is a cycle, and these
cycles give precisely the remaining relations in \eqref{eq:quot}.
\end{proof}

\subsection{Lifting cycles}\label{sub:descent}
The following result explains why the length four part of the
third homology suffices. We prove the vanishing hypothesis in
Theorem~\ref{thm:high}.

\begin{thm}\label{thm:descent}
If $S_r=0$ for $r\ge5$, the map $E\to G$ is an isomorphism and there
is a surjection $S_4\to\Delta$ natural under substitutions of special
Jordan words.
\end{thm}
\begin{proof}
For an augmentation-preserving anti-involution $*$ on an augmented
algebra use
\[
 \sigma_j(a_1|\cdots|a_j)=(-1)^{\binom{j-1}2}a_j^*|\cdots|a_1^* .
\]
The merge in position $i$ goes to position $j-i$. The ratio of the
two merge signs is $(-1)^{j-2}$, just the ratio of the prefactors
for $j$ and $j-1$. Thus $\sigma$ commutes with $\partial$.
Take word reversal on $T$ and the anti-involution fixing $A$ on $F,E,G$.
On an algebra element of length $s$ in the latter three algebras,
$*$ acts by $(-1)^{\binom s2}$.

\emph{Two consequences of reversal.}
First, $\sigma_3$ acts trivially on $S_4$. Under \eqref{eq:quot} a
representative is a sum of $t|u$ with $t\in R$ and $u\in F_2$.
The two internal signs cancel and $\sigma_2$ exchanges $t,u$.
For $u=ab$ we have, modulo $\partial C_3$,
\[
             ab|t\sim a|bt=a|tb\sim at|b=ta|b\sim t|ab .
\]
Second, the fixed part of $\bbar_2(G)_3$ consists of boundaries.
It is spanned by $f(a,b,c)=(a\w b)|c-c|(a\w b)$, using the images
of the wedges in $G_2$. We have
\[
       \partial(a|b|c-c|b|a)=f(a,b,c)+f(b,c,a).
\]
Taking the first cyclic equation minus the second plus the third
gives $2f(a,b,c)$.

\emph{Lifting a class in length four.}
Induct on the ordinary degree $n$ to prove $E=G$, starting with
$n=1$. Suppose the assertion holds below $n$. In degree $n$ the map
$\bbar_j(E)\to\bbar_j(G)$ is then an isomorphism for $j\ge2$, as each
entry has smaller positive degree. The third homology uses only
$j=4,3,2$. In particular it is already identified with $S_r$ in
length $r$ and degree $n$.

Represent a class in length four by an invariant three-cycle, using
the first consequence and averaging. Lift the cycle to an invariant
three-chain of filtration length at most four over $T$. The boundary
has length at most three. By the second consequence we can subtract
an invariant three-chain of length three to kill the length-three
symbol of the boundary. The remaining boundary has two factors in
$A$, is symmetric, and has product zero. We have obtained a lift $q$
with
\begin{equation}\label{eq:lift}
                        \partial q\in\ker(m:S^2 A\to A).
\end{equation}
For a zero class, the length-four symbol is a four-chain boundary.
Subtract the boundary of a lift of this four-chain. What remains
belongs to $A^{\otimes3}$, so Lemma~\ref{lem:bar3} gives zero in
$\Delta$. Applying this to a difference proves independence of choices.

\emph{The induction step.}
We show that every two-cycle over $G$ of degree $n$ and length
$s\ge3$ is a boundary. Lift it to a two-chain over $T$. Its product
has length at most $s-1$. Subtract a two-chain of length at most
$s-1$ with this product. Indeed a product of at least two Jordan
factors can be split after the first factor. A single Jordan factor
of degree $n\ge2$ is a sum of symmetrized products, and $s-1\ge2$.
This gives an actual cycle $u$ with the prescribed symbol.
Write $u=\partial y$, since $T$ is free associative. Indeed, for
each associative word the coefficients of its cuts in $u$ sum to
zero. Two consecutive cuts differ by $\partial(a|b|c)$ with $b$
the letter between the cuts.

If the top length $l$ of $y$ exceeds $s$, its symbol is a three-cycle.
For $l\ge5$ it is a boundary by hypothesis. Subtract a four-chain
boundary lifting it. For $l=4>s$ first subtract a lift \eqref{eq:lift}
of its class and then a four-chain boundary. This changes $u$ only
in length two. Repeating gives a chain of length at most $s$ whose
boundary has the required length-$s$ symbol.

Now split an element of $\ker(E\to G)$ of degree $n$ and length
$s\ge3$ after the first factor in each monomial. This two-chain over
$E$ becomes a cycle over $G$, hence a boundary there. Since the chain
spaces in degrees two and three are already identified, it is a
boundary over $E$. Its product is therefore zero. Lemma~\ref{lem:D}
handles lengths at most two, completing the induction.

\emph{The map to the root.}
We can now use \eqref{eq:lift} in every degree, sending a class to
the image of $\partial q$ in $\Delta$. Substitution of words in $A$ extends to $T$, preserves the
augmentation and the filtration, and commutes with reversal. Independence of
choices gives naturality. For any $u\in\ker m$ write $u=\partial y$
over $T$. As above we may remove all lengths greater than four from
$y$. Subtract a lift \eqref{eq:lift} of the length-four class, if
present, and then a four-chain boundary. The remaining three-chain
lies in $A^{\otimes3}$ and its boundary is zero in $\Delta$ by
Lemma~\ref{lem:bar3}. This proves surjectivity.
\end{proof}

\section{Poisson brackets and closed forms}\label{sec:symbol}

We compare $E$ and $G$ by assigning a symbol to each Jordan word.
For example the symbols of $x_i$ and $x_i\circ x_j$ will be $y_i$
and $s_i y_j+s_j y_i$. If the word is a product of three letters,
a Poisson bracket occurs as well. In this section we construct the
symbol map and determine its image. Section~\ref{sec:inverse}
determines its kernel.

For a supercommutative algebra $B$ let $\Pois(B)$ be the algebra
obtained by freely adjoining an even Poisson bracket to $B$. Thus
$\Pois(\Sym W)=\Sym(\Lie W)$, with the bracket extended from the
free Lie superalgebra by the derivation rule. The symmetric and Lie
operations here use signed permutations. For a quotient of $\Sym W$
we impose the defining relations and all their iterated brackets.
For related quantizations see Shestakov \cite{Sh93,Sh94}.

\subsection{Quantization}
Take two copies of $V$, with generators $s_i$ even and $y_i$ odd,
and put
\[
 C=\Sym(V_s)\otimes\Lambda V_y,\qquad
                      \cP_C=\Pois(C).
\]
Both sets of letters have ordinary degree one. Give $s_i$ weight zero,
$y_i$ weight one and the bracket weight $-2$. Thus
$\wt\{f,g\}=\wt f+\wt g-2$. The parity equals the weight modulo two.

Let $\mathfrak l$ be the free Lie superalgebra on $V_s\oplus V_y$.
Over $\kk[t]$ take its enveloping algebra $\mathscr U_t$ after scaling
the bracket by $2t^2$. By the super PBW theorem \cite[Theorem~6.1.1]{Musson}
this algebra is free over
$\kk[t]$, with reduction $\mathscr U_t/t\mathscr U_t=\cP_C$.
Indeed the ordered monomials, with odd basis elements used at most
once, span by reordering over $\kk[t]$ and are independent over
$\kk(t)$ by PBW, degree by degree.
Dividing the supercommutator by $2t^2$ and reducing modulo $t$ gives
the Poisson bracket. This is well-defined by PBW and agrees on the
generators, hence everywhere by the derivation rule.

In the underlying ordinary associative algebra with $t$ inverted make
the substitution
\begin{equation}\label{eq:quant}
                 x_i\longmapsto s_i+t^{-1}y_i.
\end{equation}
Denote this homomorphism by $\theta$. The space
$\mathscr P=(\mathscr U_t)_{\bar0}+t^{-1}(\mathscr U_t)_{\bar1}$
is closed under $\circ$, since the ordinary anticommutator of two
odd elements is their supercommutator. Indeed the odd-odd term
$t^{-2}(YY'+Y'Y)/2$ lies in $(\mathscr U_t)_{\bar0}$.
Thus the image of any $a\in A$
can be written uniquely $S+t^{-1}Y$ with $S$ even and $Y$ odd.
Denote their reductions by $s(a),y(a)$. Direct multiplication gives
\begin{equation}\label{eq:pair}
 \begin{aligned}
  s(a\circ b)&=s(a)s(b)+\{y(a),y(b)\},\\
  y(a\circ b)&=s(a)y(b)+s(b)y(a).
 \end{aligned}
\end{equation}
These elements have weights zero and one. For instance,
\[
 y((x_i\circ x_j)\circ x_k)
   =s_i s_j y_k+s_i s_k y_j+s_j s_k y_i+\{y_i,y_j\}y_k .
\]
On $\cF_r T$ the coefficient
obtained by multiplying by $t^r$ and reducing modulo $t$ factors through
$G_r$. It sends the symbol of $a_1\cdots a_r$ to
$y(a_1)\cdots y(a_r)$.

Put $\nabla_{ab}c=[L_a,L_b]c=\tfrac14D_{a,b}c$ for $a,b,c\in A$.
Taking differences in \eqref{eq:pair} gives
\begin{equation}\label{eq:triple}
        y(\nabla_{ab}c)=\{y(a)y(b),y(c)\}
             = y(a)\{y(b),y(c)\}-y(b)\{y(a),y(c)\}.
\end{equation}
The images of $R$ vanish by the second identity in \eqref{eq:pair}.
Place a copy of $A$ in odd weight one, denoting its elements by $Y_a$.
Define
\begin{equation}\label{eq:U}
       U=\Pois(\Lambda A)\big/
       \big( R,\ \{Y_aY_b,Y_c\}-Y_{\nabla_{ab}c}\big)_{\rm Pois}.
\end{equation}
The ideal is a Poisson ideal. In particular $U$ can have negative
weights. In any length $r$ the diagram
\begin{equation}\label{eq:square}
\begin{array}{ccc}
 E_r&\longrightarrow&G_r\\
 \downarrow&&\downarrow\\
 U_r&\longrightarrow&(\cP_C)_r
\end{array}
\end{equation}
commutes. Its bottom arrow sends $Y_a$ to $y(a)$.

\subsection{Products of single letters}\label{sub:even}
In formulas involving the odd $Y_a$ we use independent odd parameters
$\epsilon_i$. Replace $Y_{a_i}$ by $\epsilon_iY_{a_i}$ and take the
coefficient of $\epsilon_1\cdots\epsilon_n$ at the end. The inputs
are now even. For instance, moving the parameters in
$(\epsilon_2Y_b)(\epsilon_1Y_a)$ to the front gives
$\epsilon_1\epsilon_2Y_bY_a$. This convention will also be used
for products in $E$. In particular a map
$D(u,v)w$ on weight-one inputs is the scalar extension, with the tensor
signs, of
\[
             D(Y_a,Y_b)Y_c=Y_{\nabla_{ab}c}.
\]
In total-even notation $D(u,v)=D(v,u)$, the three cyclic terms
$D(u,v)w$ sum to zero, and in $U$ one has $D(u,v)w=\{uv,w\}$.
We call a product $\epsilon_iY_{a_i}$ an even copy of $a_i$.
We use these copies only in formulas multilinear in the positions.
It is valid with relations as well. For a sum of tensors in a fixed
set of positions use the same ordered parameters in all summands.
Moving the parameters to the front recovers precisely the signed
tensor identity, since a permutation of odd positions contributes
its sign. In particular the coefficient of the ordered parameters in
$D(\epsilon_1Y_a,\epsilon_2Y_b)(\epsilon_3Y_c)$ is
$-Y_{\nabla_{ab}c}$. We can always introduce more parameters in
a larger exterior algebra.

For these even arguments we have
\begin{equation}\label{eq:replace}
 \begin{split}
       \{a,uv\}&=-D(u,v)a,\\
       uv\{a,b\}&=B_{ab}(u,v)
          :=\tfrac12\big(uD(v,a)b+vD(u,a)b-aD(u,v)b\big).
 \end{split}
\end{equation}
Indeed on replacing $D(v,a)b$ by $v\{a,b\}+a\{v,b\}$ and expanding
the other two terms, only $uv\{a,b\}$ remains.
\begin{lem}\label{lem:onto}
$E_r\to U_r$ is surjective for $r\ge2$.
\end{lem}
\begin{proof}
Write a Poisson monomial as a product of Lie words. Call a factor consisting of just one input a singleton. A word of length $l\ge2$ has weight $2-l$.
Multiplying such a word into at least $l$ singletons yields a sum of
pure singleton products. For $l=2$ this is \eqref{eq:replace}.
For a longer word we may use right-nested brackets. Multiplication
by $\{a,v\}$ is the commutator of $\{a,-\}$ with multiplication by $v$.
On $r\ge l$ singletons the term in which we first multiply by $v$
has $r+3-l\ge3$ singletons by induction. In the other term the
derivation acts first on $r\ge3$ singletons. In either case we can
use two of the remaining singletons in \eqref{eq:replace} for each
new bracket. In the second case this leaves $r-1\ge l-1$ singletons
for $v$. Finally, the nonsingleton factors have nonpositive weight.
Adjoining them in any order, we always have at least $l$ singletons
before a factor of length $l$ if the final weight is at least two.
\end{proof}

\subsection{The number of brackets}\label{sub:triangle}

Give $U$ the decreasing filtration by the span of expressions with at
least $b$ explicit Poisson brackets. A Jordan operation inside an input
$Y_a$ is not counted. In fixed ordinary degree and weight this filtration
is finite, since an expression of weight $r$ with $b$ brackets has
$r+2b$ inputs, all of positive ordinary degree. Use the same bracket
filtration in $\cP_C$. Its associated graded algebra is itself. Let
\[
            B=E(\Sym^+ V),\qquad \cP=\Pois(B),
\]
where $E(-)$ denotes construction \eqref{eq:R} and $\Sym^+ V$ is the
free commutative associative algebra without constants. Let $\mathrm d$
be the odd derivation of $C$ with $\mathrm d s_i=y_i$ and
$\mathrm d y_i=0$.

We use the following observation here and in Section~\ref{sec:inverse}. Suppose a multilinear
expression in $m\ge5$ positions is alternating in the first two
positions and separately in the remaining positions. If the sum
over the three cyclic orders of the first three positions is zero,
the expression vanishes. In fact, for each pair $\{i,j\}$ put these
two positions first, and multiply the result by the sign of the
rearrangement. This defines a value $e_{ij}=e_{ji}$ independent of
the orders within the two groups. Then
$e_{ij}+e_{jk}+e_{ki}=0$ for each triangle. For fixed $i,j$ the
differences $e_{iu}-e_{ju}$ sum to zero in pairs as $u$ ranges over
the other positions. There are at least three such positions, so all
differences vanish. The common edge value is zero by the triangle
equation. We refer to this as the triangle argument.

\begin{prop}\label{prop:upper}
For $r\ge2$ there are maps
\begin{equation}\label{eq:sandwich}
        \cP_r\twoheadrightarrow \gr U_r
                     \longrightarrow(\cP_C)_r
\end{equation}
whose composite is induced by $Y_f\mapsto\mathrm d f$ for
$f\in\Sym^+ V$.
\end{prop}
\begin{proof}
We first explain why associators disappear in the indicated graded
pieces. In $E_l$ with $l\ge2$, let $H_l$ be the span of products with a
factor of the form $\nabla_{ab}c$. We claim that a product having a
factor from the Jordan ideal generated by the associators belongs to
$H_l$. The associators are exactly the operations $\nabla_{ab}c$ up to
permuting their inputs. Along the path above one of them, use
\[
       v\circ(w\circ h)=h\circ(w\circ v)+\nabla_{v h} w .
\]
Applying this first at the root of that factor and repeating reduces the
problem to at most one multiplication above the associator. Modulo $H_l$
consider
\begin{equation}\label{eq:triangle}
       ((\nabla_{ab}c)\circ v_1)\w v_2\w\cdots\w v_l .
\end{equation}
Interchanging $v_1,v_2$ and adding gives a term with the separate
factor $\nabla_{ab}c$ by \eqref{eq:split}. Interchanging $c,v_1$
and adding gives $\nabla_{ab}(c\circ v_1)$ in the first factor.
Thus modulo $H_l$ we have alternation in $c,v_1,\ldots,v_l$.
We also have alternation in $a,b$ and the cyclic identity on $a,b,c$.
The triangle argument with $m=l+3$ proves the claim.

Suppose that a Poisson monomial of weight $r\ge2$ with $b$ brackets has
an input from the associator ideal. If it is a singleton, there are at
least $r$ singletons in total. Apply the claim to them and replace a
displayed $\nabla$ by a bracket using \eqref{eq:U}. The expression
now has at least $b+1$ brackets. If the designated input is within a
Lie word, put it innermost by Jacobi and write, for homogeneous inputs,
\[
        \{a,h\}P=\{a,hP\}-(-1)^{|a||h|}h\{a,P\}.
\]
Here $|\,\cdot\,|$ in an exponent denotes parity. In both terms the
word containing the designated input has been shortened, taking the
outer bracket off temporarily in the first term. The product $hP$ has
weight $r+1$ with one fewer bracket. The second term has the original
weight and bracket count. Induction on the designated word length,
simultaneously for all $r\ge2$, increases the number of brackets in
both terms as required.

The associative commutative quotient of $A$ is $\Sym^+ V$. Indeed
commutativization of $T$ gives one direction and freeness of the
commutative algebra the other. Choose a Jordan lift of every $f$ in
this quotient, linearly, for example by symmetrizing a bracketing.
In any Poisson expression of weight at least two the associated graded
value is independent of the lifts by the preceding paragraph.
For relations $R$ in $B$, the lifts of products may therefore be
chosen as the corresponding Jordan products, even inside iterated
brackets. This proves the first map and its surjectivity. Finally,
the terms of bracket count zero in \eqref{eq:pair} are $f$ and
$\mathrm d f$, respectively. The second map in \eqref{eq:sandwich}
comes from \eqref{eq:square} with exactly the asserted composite.
\end{proof}

\subsection{Closed forms}\label{sec:forms}
We next study the composite in \eqref{eq:sandwich}. The Poisson
envelope of a smooth algebra can be described in terms of
differentials (see Corti\~nas \cite{Cor}). Here the algebra of
closed forms has a singularity at the vertex of a cone. We give the
bound needed there in Proposition~\ref{prop:differentials}.

\begin{lem}\label{lem:closed}
The homomorphism $B\to C$ given by $Y_f\mapsto\mathrm d f$ identifies
$B$ with $\ker\mathrm d$, including the constants.
\end{lem}
\begin{proof}
The relations of $B$ hold by the derivation rule. By
\eqref{eq:split}, $B_r$ for $r\ge1$ is spanned by products in which
the first $r-1$ exterior factors are letters. Thus there is a surjection
$\Lambda^{r-1}V\otimes\Sym^+ V\to B_r$. Its composite into $C$
is, up to sign, the differential on polynomial forms.
The de Rham complex is exact in positive ordinary degree, since
contraction taking $y_i$ back to $s_i$ anticommutes with $\mathrm d$
up to the ordinary degree operator. To see that this accounts for the whole kernel, let a tensor
map to zero. If $r=1$ the differential on positive-degree polynomials
is injective. For $r\ge2$ exactness writes the tensor as a sum of
products of $r-2$ constant one-forms with a differential of a
polynomial of degree at least two. Such terms vanish in $B$ by
$\sum_i x_i\w\partial_i f=0$ for $f$ of degree at least two. To verify
this last equality it suffices to take $f=x^{m+1}$ by polarization.
Equation \eqref{eq:split} gives $x^m\w x=m x\w x^m$, whence
$x\w x^m=0$.
\end{proof}

We transpose polynomial functors, tensoring multilinear components in
ordinary degree $n$ by the sign representation of $\mathfrak S_n$.
This is exact in characteristic zero and commutes with tensor products,
with the sign of the block permutation. We simultaneously add ordinary
degree modulo two to the old parity. More explicitly, two blocks of
ordinary degrees $m,n$ and old parities $e,f$ first exchange with sign
$(-1)^{ef+mn}$. Twist the product identification by $(-1)^{mf}$ to
obtain exchange sign $(-1)^{(e+m)(f+n)}$. The twist is bilinear and
hence associative. This transfers commutative and Lie products, the
even universal derivation and their relations to the new parity.
For the odd differential the sign of the second Leibniz term after
twisting has exponent $e+m+m(f+1)\equiv e+mf\pmod 2$, as required. We can therefore transpose the map of Poisson envelopes and work with
\[
   C^{\mathrm t}=\Sym(V_y)\otimes\Lambda V_s,\qquad
   B^{\mathrm t}=\ker\Big(\sum_i y_i\partial_{s_i}\Big)\subset C^{\mathrm t}.
\]
Here $y_i$ is even and $s_i$ is odd. For the rest of this section all
modules and operations use this convention. Their weight before applying
Poisson brackets is the polynomial degree in $y$.

Set $P=\mathbb P(V^*)$ with $H^0(\cO(1))=V$ and let
\[
  0\longrightarrow B_0\longrightarrow V\otimes\cO
       \longrightarrow\cO(1)\longrightarrow0,\qquad
          \cA=\Lambda B_0 .
\]
We work first in finite dimension with $\dim V\ge2$.
We write $\Lambda^j B_0(k)$ for $(\Lambda^j B_0)\otimes\cO(k)$.
On inverting $y_i$, put $s'_j=s_j-(y_j/y_i)s_i$ for $j\ne i$.
The localized $B^{\mathrm t}$ is the supercommutative algebra on all
$y_j$, $y_i^{-1}$ and the $s'_j$ with the indicated inversion.
Indeed in these coordinates the differential is $y_i\partial_{s_i}$.
The localized $C^{\mathrm t}$ is obtained by adjoining the independent
odd letter $s_i$. For $k\ge0$,
\begin{equation}\label{eq:sections}
                      B^{\mathrm t}_k=H^0(P,\cA(k)).
\end{equation}
Indeed the kernel sheaf of contraction
$\Lambda^j V\otimes\cO\to\Lambda^{j-1}V\otimes\cO(1)$ is
$\Lambda^j B_0$. Twist by $k$ and take sections. This gives the
kernel on polynomial coefficients of degree $k$ in the $y_i$. The weight-one generators of $B^{\mathrm t}$ are
\[
          \mathscr W=\bigoplus_{j\ge0}\mathscr W_j,\qquad \mathscr W_j=\Lambda^{j+1}V,\qquad
       Y_I=\mathrm d(s_{i_0}\cdots s_{i_j})\quad (|I|=j+1).
\]
Indeed contraction of a constant exterior form of positive degree
is injective by exactness in positive ordinary degrees. The parity
of $\mathscr W_j$ is $j\bmod2$.

\subsection{Differentials at the vertex}

Let $\Omega=\Omega^1_{B^{\mathrm t}/\kk}$ have the \emph{even}
universal derivation $\diff$. Write $\cQ=\widetilde\Omega(1)$, taking
the sheaf on $P$ in the $y$-grading. Thus we sheafify the differentials
on the cone, keeping the radial direction. On each chart one has
the local basis $\diff y_j$ for all $j$ and $\diff s'_j$ for $j\ne i$
before taking the degree component. The former have weight one and the
latter weight zero. Changing charts, the terms from differentiating
the coefficients of $s'_j$ involve only the $\diff y_j$. Therefore
there is an exact sequence of locally free $\cA$-modules
\begin{equation}\label{eq:Q}
     0\to\cA\otimes V\to\cQ\to
                    \cA\otimes\Pi B_0(1)\to0,
\end{equation}
where $\Pi$ denotes parity reversal.

A bundle $H$ on $P$ is $m$-regular if $H^i(P,H(m-i))=0$ for all
$i>0$. By the Castelnuovo--Mumford lemma
\cite[Theorem~1.8.5]{Laz}, a $0$-regular bundle is globally generated
and remains $0$-regular after any positive twist.
Its evaluation kernel is $1$-regular by the cohomology sequence.
Repeating evaluation after twisting the kernel by one gives a resolution
by sums of $\cO(-j)$ in step $j$. Tensoring this with another $0$-regular
bundle and using the defining vanishings shows that the tensor product
is $0$-regular. One may stop the resolution beyond the dimension of $P$.
By twisting, regularity bounds add for tensor products of bundles
\cite[Propositions~1.8.8 and~1.8.9]{Laz}.
Every $\Lambda^j B_0$ is $1$-regular. Indeed use induction with
\[
 0\to\Lambda^{j+1}B_0\longrightarrow\Lambda^{j+1}V\otimes\cO
          \longrightarrow\Lambda^j B_0(1)\to0 .
\]
Surjectivity on sections is precisely the weight-one description above.
In particular $\cA$ is $1$-regular and $B_0(1)$ is $0$-regular.

\begin{prop}\label{prop:differentials}
For every $l\ge0$ and $k\ge2$, sheafification gives an isomorphism
\begin{equation}\label{eq:tensor}
  \big(\Omega^{\otimes_{B^{\mathrm t}} l}\big)_{k+l}
   \ \xrightarrow{\ \sim\ }\
       H^0(P,\cQ^{\otimes_{\cA}l}(k)).
\end{equation}
For $k\ge1$ the right-hand side is generated by the images of
$B^{\mathrm t}_k\otimes \mathscr W^{\otimes l}$ via the universal differentials.
\end{prop}
\begin{proof}
Let $\cK_1$ be the kernel of
$\cA\otimes \mathscr W\to\cQ$, $Y_I\mapsto\diff Y_I$.
The $\mathscr W_0$ term maps isomorphically onto the left member of
\eqref{eq:Q}. Modulo this member the map on $\mathscr W_1$ is induced by the
Euler contraction $\Lambda^2 V\otimes\cO\to B_0(1)$, with kernel
$\Lambda^2 B_0$. Thus evaluation is onto. Filtering by the highest
index $j$ included in $\mathscr W$, the successive quotients of $\cK_1$ are
\begin{equation}\label{eq:K1}
       \cA\otimes\Lambda^2B_0,\qquad
                      \cA\otimes \mathscr W_j\quad(j\ge2),
\end{equation}
with the corresponding parities.

For labels that may repeat, put $I=(i_0,\ldots,i_j)$. We use the relations
\begin{align}
      y_iY_{jk}-y_jY_{ik}+y_kY_{ij}&=0,\notag\\
      j y_uY_I+\sum_{a=0}^{j}(-1)^a
                 Y_{u i_a}Y_{I\setminus i_a}&=0\quad(j\ge2). \label{eq:cone}
\end{align}
Indeed $Y_{ui}=y_u s_i-y_i s_u$. The terms containing the displayed
$s_u$ add up to zero by $\mathrm d^2=0$. For each $i_b$ contributing
$y_{i_b}$ to $Y_I$ there are $j$ choices of $i_a$ with $a\ne b$.
Moving $s_{i_a}$ back to its position after deleting $s_{i_b}$ gives
sign $(-1)^{b+1}$ including the two expansion signs. The remaining
sum is $-j y_uY_I$. Take a formal indexing space $H$ with
$\Lambda^3 V$ for the first group of relations and $V\otimes \mathscr W_j$
for each further group. Applying $\diff$ gives a surjection
\[
                 \cA(-1)\otimes H\ \longrightarrow\ \cK_1 .
\]
On the first quotient in \eqref{eq:K1} it is the contraction from
$\Lambda^3 V$ to $\Lambda^2 B_0(1)$ before restoring the twist.
On the $j$th quotient only $j y_u\diff Y_I$ remains. Each diagonal
map is locally onto. Thus the kernel $\cK_2$ has successive quotients
\[
           \cA\otimes\Lambda^3 B_0(-1),\qquad
              \cA\otimes B_0(-1)\otimes \mathscr W_j\quad (j\ge2).
\]
All the sequences just used split locally as $\cA$-modules.

Write $Q_t=\cQ^{\otimes_{\cA}t}$ with $Q_0=\cA$. From
\eqref{eq:Q} the filtration on each tensor product over $\cA$ uses
just one copy of $\cA$. The other factors from $Q_t$ are $V\otimes\cO$
or $\Pi B_0(1)$, both $0$-regular. The preceding descriptions give
\[
 \operatorname{reg}(\cK_1\otimes_{\cA}Q_t)\le2,\qquad
 \operatorname{reg}(\cK_2\otimes_{\cA}Q_t)\le3 .
\]
For $k\ge1$ the first bound gives vanishing of $H^1$ after twisting
by $k$. Thus $\mathscr W\otimes H^0(Q_t(k))\to H^0(Q_{t+1}(k))$ is onto.
Starting with \eqref{eq:sections} proves the generation assertion.

For injectivity let $k\ge2$ and $l=t+1$. Represent an element
mapping to zero by a tensor in $B^{\mathrm t}_k\otimes \mathscr W^{\otimes l}$,
using the fact that the $Y_I$ generate $B^{\mathrm t}$. Taking
sections in the last $t$ positions gives an element of
$H^0((\cK_1\otimes_{\cA}Q_t)(k))$. By the second bound it lifts to
$H\otimes H^0(Q_t(k-1))$, since
$H^1((\cK_2\otimes_{\cA}Q_t)(k))=0$. Since $k-1\ge1$, the generation just proved allows us to write the
lift using
$H\otimes B^{\mathrm t}_{k-1}\otimes \mathscr W^{\otimes t}$.
Subtract the corresponding differentials of \eqref{eq:cone} times
these tensors. The result is now zero in $\mathscr W\otimes H^0(Q_t(k))$.
Taking coefficients in a basis of $\mathscr W$ gives relations in the last
$t$ positions. Each is zero in the algebraic tensor product by
induction, with \eqref{eq:sections} as the case $l=0$. The subtracted relations are already zero there. This
proves \eqref{eq:tensor}.
\end{proof}

\subsection{The number of nonsingleton factors}
In fixed weight $r$ and fixed bracket count $b$ in $\cP^{\mathrm t}$
we filter decreasingly by the number of Lie factors with at least two
inputs. Thus an expression having at least $h$ such factors belongs to
step $h$. If there are $m_l$ factors of length $l\ge2$, put
\begin{equation}\label{eq:lengths}
 b=\sum_l(l-1)m_l,\qquad h=\sum_l m_l,\qquad
 q=\sum_l l m_l,\qquad k=r+2b-q=r+\sum_l(l-2)m_l .
\end{equation}
The $k$ remaining inputs are singletons. We use the analogous filtration
on $\cP_C^{\mathrm t}$, allowing the free inputs $s_i$ to have weight
zero in that target.

\begin{thm}\label{thm:embed}
For $r\ge2$ the composite in \eqref{eq:sandwich} is injective. In particular
$\cP_r\cong\gr U_r$ and $U_r\hookrightarrow(\cP_C)_r$. After transposition,
the graded pieces for the second filtration on $\cP_r$ are direct sums
over the corresponding sequences $\mathbf m=(m_l)$ of
\begin{equation}\label{eq:sectionsD}
 H^0(P,\cD_{\mathbf m}(r)),\qquad
 \cD_{\mathbf m}=
 \left(\bigotimes_{l\ge2,\ \cA}
      \Sym_{\cA}^{m_l}(\Lie_{l,\cA}(\cQ))\right)
                     \left(\sum_{l\ge2}(l-2)m_l\right).
\end{equation}
The empty tensor is $\cA$. Each $\cD_{\mathbf m}$ is $1$-regular.
The identifications respect multiplication by the original $y_i$.
\end{thm}
\begin{proof}
Write $B'=B^{\mathrm t}$. At the indicated step a direct sum of spaces
\begin{equation}\label{eq:omegaLie}
 \left(\bigotimes_{l\ge2,\ B'}
       \Sym_{B'}^{m_l}\big(\Lie_{l,B'}(\Omega)\big)\right)_{k+q}
\end{equation}
surjects onto the associated graded. To define the map, put $f$ in a
Lie input for $\diff f$ and multiply the coefficients outside the Lie
words. The Leibniz relation in that input holds in the associated graded.
Indeed expand a product $fg$ along the path to the root of its bracket
tree. When the factor carried outside is hit by a later bracket, it
creates a second nonsingleton factor while the first bracket still
belongs to another nonsingleton factor. Such terms are of filtration
at least $h+1$. The remaining terms are the two Leibniz terms with
the signs obtained by moving the coefficients outside. Equivalently,
for a fixed bracket tree its class in this quotient is a derivation
in each slot. Jacobi, antisymmetry and the
graded commutativity of whole factors hold in the target. This gives
the asserted surjection. Injectivity will follow by working in the
free algebra.

For the free algebra $C^{\mathrm t}$ the corresponding description in
terms of its differential module is an isomorphism, simply by taking
the free Lie superalgebra on $s_i,y_i$ and its symmetric algebra.
The maps between the two descriptions are the maps of differentials
induced by $B'\subset C^{\mathrm t}$. On every chart $y_i\ne0$ these
are split injections after extending scalars, since $C^{\mathrm t}$
there is obtained by adjoining an independent odd generator. The
extension of scalars itself is free with a retraction. More precisely, the map of differentials after extension is the
inclusion of the first summand in
\[
     (C^{\mathrm t}\otimes_{B'}\Omega)\oplus C^{\mathrm t}\diff s_i
\]
after localization. Tensor powers therefore remain injective.
The operations in \eqref{eq:omegaLie} are direct summands of tensor
powers given by permutations of finitely many slots over $\kk$.
For the Lie operation one can use the Dynkin projection, or the
multilinear Lie representation and semisimplicity. The projections
use the super signs. Thus by Proposition~\ref{prop:differentials},
as $k\ge r\ge2$, no common kernel of restriction to the charts remains.
Different sequences $\mathbf m$ have separate summands in the free
target. This proves injectivity on the associated graded and identifies
it with \eqref{eq:omegaLie}, hence with \eqref{eq:sectionsD}.

Equation \eqref{eq:Q} filters each tensor power over $\cA$ with
successive quotients equal to $\cA$ tensored over $\cO$ with products
of the $0$-regular bundles $V\otimes\cO$ and $\Pi B_0(1)$. The same
regularity bound holds after projection and after the nonnegative
twist in \eqref{eq:sectionsD}. This proves the stated bound.
Multiplication by $y_i$ affects only coefficients throughout.
Both filtrations are finite in fixed ordinary degree, so we can return
first to \eqref{eq:sandwich} and then to $U_r$. Transposition back is
exact. This proves the assertions in all dimensions by multilinearization.
\end{proof}

\section{The kernel of the symbol map}\label{sec:inverse}

Put
\begin{equation}\label{eq:torsion}
\begin{gathered}
 Q(x,y)=4(x\circ y)^2-2U_x(y^2)-2U_y(x^2)=[x,y]^2,\\
 \tau(x,y)=x\w Q(x,y),\qquad T_2=\langle\tau(x,y):x,y\in A\rangle,
 \qquad T_3=T_2\w A .
\end{gathered}
\end{equation}
Expanding the first line gives $xyxy-xyyx-yxxy+yxyx$ in $T$.
Thus the square of a commutator belongs to $A$ although the commutator
itself changes sign under reversal.

\begin{thm}\label{thm:inverse}
The map $E_r\to U_r$ is onto for $r\ge2$ with kernel
\[
      \ker(E_r\to U_r)=
     \begin{cases}
        T_2&r=2,\\
        T_3&r=3,\\
        0&r\ge4.
     \end{cases}
\]
\end{thm}

We construct an inverse with values in $\ov E=E/(T_2)$.
To multiply by a bracket $\{a,b\}$ we use two of the singletons
as in \eqref{eq:replace}. The first question is whether the answer
depends on the two positions.

\subsection{Changing the pair of positions}
Use the even arguments of Section~\ref{sub:even}, suppressing the
odd parameters. Write $D(u,v)$ for the derivation on products acting
on each singleton as in \eqref{eq:replace}. In $E$ we have
\begin{align}
 D(u,v)w+D(v,w)u+D(w,u)v&=0,\notag\\
 D(u,v)w\cdot z+w\cdot D(u,v)z+
 D(w,z)u\cdot v+u\cdot D(w,z)v&=0 .\label{eq:Drels}
\end{align}
The first relation is Jacobi. For the second, remove the parameters
and apply Lemma~\ref{lem:D}. Up to a common factor $1/4$ the image is
$[[u,v],[w,z]]+[[w,z],[u,v]]$ on the original odd inputs. The
commutator derivation rule shows that the $D$'s preserve $R$ and act
by derivations of the ternary operation. It also gives
$\sum_i D(u_i,v_i)=0$ if $\sum_i u_i v_i$ is a relation in $R$.

\begin{lem}\label{lem:local}
In $E$ the expression $B_{ab}(u,v)$ in \eqref{eq:replace} is
skew in $a,b$, symmetric in $u,v$, and satisfies
\begin{align}
 B_{ab}(u,v)+B_{ub}(a,v)&=vD(u,a)b,\label{eq:Btwo}\\
 B_{ab}(u,v)w&=B_{ab}(u,w)v .\label{eq:slide}
\end{align}
\end{lem}
\begin{proof}
Symmetry in $u,v$ and \eqref{eq:Btwo} follow by expansion.
Using the cyclic identity, $2(B_{ab}(u,v)+B_{ba}(u,v))$ is the
negative of the second expression in \eqref{eq:Drels} with $w=a,z=b$.
For the last assertion put
\[
       F(v,w,u,a,b)=B_{ab}(u,v)w-B_{ab}(u,w)v .
\]
By \eqref{eq:Btwo} it is skew in $u,a$. Hence it is alternating in
$u,a,b$ and separately in $v,w$. The cyclic sum over $v,w,u$ is
zero by symmetry in the two positions of $B_{ab}$. Apply the
triangle argument of Section~\ref{sub:triangle} with five positions.
\end{proof}

For example, \eqref{eq:Btwo} expresses $D(u,a)b$ times one further
singleton as the sum of two expressions for a single bracket.
By \eqref{eq:slide} each bracket can use any two of the other
positions. Thus every formal identity with one bracket, obtained by
expanding $D(u,a)b=u\{a,b\}+a\{u,b\}$ on at least four inputs, holds
in $E$ after this replacement.

Take the even copies of $x^2,x,y,y$, in this order, as $u,v,a,b$.
The coefficient of the ordered product of their parameters in
$B_{ab}(u,v)$ is
\begin{equation}\label{eq:tauB}
 \tfrac12\big(x^2\w\nabla_{xy}y-x\w\nabla_{x^2y}y
                         -y\w\nabla_{x^2x}y\big)=-\tfrac14\tau(x,y).
\end{equation}
The three orders of the parameters are $uvab,vuab,auvb$.
For the equality apply Lemma~\ref{lem:D} and use $\nabla_{x^2x}=0$
and
\[
       [[x^2,y],y]=x[[x,y],y]+[[x,y],y]x+2[x,y]^2 .
\]
Taking $a=b=c=x$ in \eqref{eq:R} gives $x^2\w x=0$.
Hence the left side of \eqref{eq:tauB} vanishes in $U$ by
\eqref{eq:replace}. On multiplying by two further singletons in $E$
we can use \eqref{eq:slide} twice to make the replacement on these
two positions, again leaving $x^2\w x$. Thus
\begin{equation}\label{eq:ann}
             T_2\subset\ker(E_2\to U_2),\qquad T_2\w A\w A=0 .
\end{equation}

\subsection{A symmetry on six letters}\label{sub:polar}
We next show how to prescribe the last position in a generator of $T_3$.
For $a,b,c,d\in A$ put
\[
 r_{ab,cd}=a\w D_{c,d}b-b\w D_{c,d}a+
             c\w D_{a,b}d-d\w D_{a,b}c .
\]
Its image under the commutator map is the sum of two opposite
commutators. Thus $r_{ab,cd}\in R$ by Lemma~\ref{lem:D}.
Expanding and using $D_{x,z}y-D_{y,z}x=D_{x,y}z$ gives in $\Lambda^3 A$
\begin{equation}\label{eq:seedcheck}
 6x\w y\w D_{x,y}z=
       -r_{xy,xy}\w z-2r_{xy,xz}\w y+2r_{xy,yz}\w x .
\end{equation}
In particular $x\w y\w D_{x,y}z=0$ in $E_3$.

\begin{lem}\label{lem:six}
Set $\chi(x,y)=\tau(x,y)\w y$. In $E_3$ we have
\begin{equation}\label{eq:six}
              \tau(x,y)\w v=\tfrac13[t]\,\chi(x,y+tv).
\end{equation}
Consequently $T_3$ is spanned by the $\chi(x,y)$.
\end{lem}
\begin{proof}
Fix $x$ and write $Xu=x\circ u$. By \eqref{eq:split} and
polarization of \eqref{eq:seedcheck}, respectively,
\[
 x\w Xu\w v=x\w u\w Xv,\qquad
 x\w D_{x,u}z\w v=x\w u\w D_{x,v}z .
\]
On the other hand
\[
 H_x(y,z)=[x,y]\circ[x,z]=D_{x,Xy}z-XD_{x,y}z .
\]
The second equality follows by expanding $[x,Xy]=x\circ[x,y]$.
Applying the two preceding interchange formulas gives
\begin{align*}
 x\w H_x(y,z)\w v
    &= x\w Xy\w D_{x,v}z-x\w y\w D_{x,Xv}z\\
    &= x\w y\w(XD_{x,v}z-D_{x,Xv}z)=x\w H_x(v,z)\w y .
\end{align*}
As $H_x(y,z)=H_x(z,y)$, the expression is symmetric in $y,z,v$.
Setting $z=y$ gives \eqref{eq:six}.
\end{proof}

\subsection{Two identities for commutators}\label{sub:local}
Two questions arise when we multiply by a bracket in length two.
Do two such multiplications commute, and does the operation preserve
the space of relations? We give two lemmas to settle
these questions. Here $x,y,z,u,v$ are ordinary letters. Write
\[
 \kappa(u\w v)=[u,v],\qquad
 t(x,y)=\kappa(\tau(x,y))=[x,[x,y]^2],\qquad D_0=\kappa(T_2).
\]
Thus $D_0$ is spanned by the $t(x,y)$ for $x,y\in A$. In this
subsection we take $\tau(x,y)$ in $\Lambda^2 A$ before passing to
$E_2$. Let $N_z u=[[u,z],z]$ and on $\Lambda^2 A$ put
\begin{equation}\label{eq:ordinaryM}
 \mathcal M_z(u\w v)=u\w N_zv-v\w N_zu-z\w[[u,v],z].
\end{equation}
In $8B_{ab}(u,v)$ remove the four parameters in the order $u,v,a,b$.
The three terms have orders $uvab,vuab,auvb$, of signs $+,-,+$.
Putting the original letters $a=b=z$ gives \eqref{eq:ordinaryM}.
The general formula follows by polarization in $z$, since
$B_{ab}$ is skew on even copies and hence symmetric in the two
original letters. In particular \eqref{eq:tauB} gives
\begin{equation}\label{eq:squareM}
      \mathcal M_y(x^2\w x)\equiv-2\tau(x,y)\pmod R,
                    \qquad \mathcal M_y R\subset\kappa^{-1}(D_0)
\end{equation}
by polarization of $r(x,x,x)=3x^2\w x$. In particular
$\kappa\mathcal M_y$ modulo $D_0$ is defined on $E_2$.

Write $u*v=uv+vu$ and denote the complete polarization of $t$ by
\[
  \Gamma(p_1,p_2,p_3\mid q_1,q_2)=
    \sum_{\sigma\in\mathfrak S_3,\ \pi\in\mathfrak S_2}
         [p_{\sigma(1)},[p_{\sigma(2)},q_{\pi(1)}]
                          [p_{\sigma(3)},q_{\pi(2)}]].
\]
Let $\Alt_{xy}$ subtract the expression with $x,y$ interchanged.

\begin{lem}\label{lem:Mcomm}
The following identity holds in the free associative algebra.
\begin{equation}\label{eq:wordC}
\begin{aligned}
3\kappa[\mathcal M_x,\mathcal M_y](u\w v)
  =\Alt_{xy}\Alt_{uv}\big(&3\Gamma(v,x,y\mid u*x,y)\\
       &+3\Gamma(x*x,u,y\mid v,y)-\Gamma(x*y,u,x\mid v,y)\big).
\end{aligned}
\end{equation}
In particular the left side belongs to $D_0$.
\end{lem}
\begin{proof}
We first show that the right side $F$ is a Lie polynomial.
Let $\partial^0_a$ be the derivation sending the letter $a$ to $1$
and the others to zero. Each position of $\Gamma$ gives zero when
filled by $1$, so only the products $*$ contribute. We have
\begin{align*}
  \partial^0_u F&=6\Alt_{xy}\Gamma(v,x,y\mid x,y)=0,\\
  \partial^0_x F&=2\Alt_{uv}\big(2\Gamma(x,u,y\mid v,y)
                            +\Gamma(y,u,y\mid v,x)\big)=0.
\end{align*}
For the last equality polarize $t(p,q+sp)=t(p,q)$. The sum obtained
by moving one entry of the list $x,u,y,y$ into the second group
next to $v$ is zero. Its term $\Gamma(x,y,y\mid v,u)$ is symmetric
in $u,v$. The other two derivatives vanish by skew symmetry.

In symmetrized PBW coordinates the four derivatives act only on
Lie factors of length one. Hence $F$ has no such factors.
Reversal acts on a product of $k$ symmetrized Lie factors of total
degree six by $(-1)^{6-k}$, and negates $F$. Thus $k=1$ or $3$.
In the latter case the three factors are commutators of letters.
Up to interchanging $u,v$ the only possibilities are the symmetrized
products of
\[
         [x,y],[x,y],[u,v]\qquad\text{or}\qquad
         [x,y],[x,u],[y,v].
\]
The first is fixed by $(x\,y)$, and the second is negated by
$(x\,y)(u\,v)$. Neither contributes after the two alternations.

Both sides of \eqref{eq:wordC} are now Lie polynomials linear in $v$.
It suffices to compare the words ending in $v$. Indeed Jacobi puts
$v$ at the end of right-nested commutators, each of which has only
one such word. Let $\rho$ retain those words and delete the final
$v$. Put $T_x(a)=x^2a-xax+ax^2$. If $a$ does not contain $v$, then
$\rho\kappa\mathcal M_x(a\w b)=2T_x(a)\rho b$ by
\eqref{eq:ordinaryM}. Thus
\[
  \tfrac12\rho\kappa\mathcal M_x\mathcal M_y(u\w v)
              =T_x(N_yu)+T_x(u)y^2+T_x(y)yu .
\]
For the other side use
\[
 \rho t(p,q)=
 \underbrace{(-p^2q^2+pq^2p+qp^2q-qpqp)}_{A(p,q)}\,\rho p+
 \underbrace{(p^2qp-pqp^2)}_{B(p,q)}\,\rho q .
\]
This follows by retaining the last factor in $[p,[p,q]^2]$,
where $p,q$ have no constant terms. Use a vertical bar for the
complete polarization of $A$ and $B$ in the two groups. Then
$\rho F=3F_1+3F_2-F_3$, where
\begin{align*}
 F_1&=\Alt_{xy}\big(A(x,y\mid u*x,y)-B(u,x,y\mid y)x\big),\\
 F_2&=\Alt_{xy}\big(B(x*x,u,y\mid y)-A(x*x,y\mid u,y)\big),\\
 F_3&=\Alt_{xy}\big(B(x*y,u,x\mid y)-A(x*y,x\mid u,y)\big).
\end{align*}
For instance the final $x$ in $F_1$ comes from $\rho(v*x)=x$.
Here are the coefficients, in order of inserting $u$ after
$0,1,2,3,4$ letters of the indicated word. The last column
is the alternating difference in $x,y$ of the formula with $T_x$.
For example in $F_2$ each term has two consecutive $x$'s or
two consecutive $y$'s. This accounts for the zero row for $xyxy$,
and the two orders in $x*x$ give the factor two.
\[
\begin{array}{c|r@{\;}r@{\;}r@{\;}r}
 &F_1&F_2&F_3&\rho\kappa[\mathcal M_x,\mathcal M_y](u\w v)/2\\
\hline
 xxyy&(0,2,0,-2,-1)&(0,0,2,-2,6)&(0,0,0,0,3)&(0,1,1,-2,2)\\
 xyxy&(0,0,-1,1,0)&(0,0,0,0,0)&(0,0,-3,3,6)&(0,0,0,0,-1)\\
 xyyx&(-2,-2,3,1,-1)&(4,0,0,-4,-2)&(6,0,-3,-3,-3)&(0,-1,2,-1,-1)
\end{array}
\]
In each row $3F_1+3F_2-F_3$ is six times the last column.
Skew symmetry in $x,y$ accounts for the remaining words.
\end{proof}

We record one fact about Lie polynomials on three letters. In the
next lemma $V$ has basis $x,y,z$, and $T^7V$ denotes its seventh
tensor power.

\begin{lem}\label{lem:contraction}
Let $\lambda:T^7 V\to(\det V)^2\otimes V$ be $\GL(V)$-equivariant.
Then
\begin{equation}\label{eq:wordP}
       \lambda\big(N_z t(x,y)\big)
          =\lambda\big([s]\,t(y+sN_zx,x)\big).
\end{equation}
\end{lem}
\begin{proof}
Identify $\Lambda^2 V$ with $(\det V)\otimes V^*$ by sending
$[a,b]$ to $c\mapsto\det(a,b,c)$, suppressing the volume factor.
We write $abc\cdot p=[a,[b,[c,p]]]$ and similarly for fewer
letters. For $p,q\in\Lambda^2V$ consider the two maps
\[
 A(a,b,c;p,q)=\lambda((abc\cdot p)*q),\qquad
 B(a,b,c;p,q)=\lambda((ab\cdot p)*(c\cdot q)).
\]
For either map $H=A,B$ there are scalars $H_{ij}$ such that
\begin{equation}\label{eq:sixcoeff}
 H(a_1,a_2,a_3;p,q)=\sum_{\{i,j,k\}=\{1,2,3\}}
                    H_{ij}\,p(a_i)q(a_j)a_k .
\end{equation}
Indeed the two determinant factors cancel. Moving the two dual
positions to the target gives an endomorphism of $V^{\otimes3}$,
so this is Schur--Weyl duality. We use the letters
$h_1,\ldots,h_6$ for the coefficients in the order
$12,13,21,23,31,32$.

\emph{The first map.}
For $p=[b,c]$ the value of $A$ is unchanged on interchanging
$b,c$ while keeping $p$ fixed, since $[[b,c],p]=0$. This gives
$h_1=h_2$. For the basis $e_i=x,y,z$ the dual bivectors $e^i$
are $[y,z],[z,x],[x,y]$. By Jacobi, $\sum_i[e_i,e^i]=0$.
Summing over $c=e_i$, $p=e^i$ in \eqref{eq:sixcoeff} gives
\[
  0=\sum_i A(a,b,e_i;e^i,q)
       =(h_1+h_4+3h_6)q(b)a+(h_3+h_2+3h_5)q(a)b.
\]
Both coefficients vanish. The factor three comes from
$\sum_i e^i(e_i)=3$.
Put $q=[x,y]$ and $r=[z,x]$. Expanding
$[z,[[x,z],q]]=-[r,[z,q]]+[q,[z,r]]$ gives
\begin{align*}
 &2A(z,x,z;q,q)-A(x,z,z;q,q)-A(y,x,z;r,q)\\
 &\qquad=A(z,z,x;q,q)+A(x,y,z;r,q)-2A(y,x,z;r,q).
\end{align*}
By \eqref{eq:sixcoeff} the coefficients of $x$ on the two sides are
$h_2+2h_5-h_4-h_6$ and $h_1+h_3+h_4-2h_2$, respectively.
Here $q$ is dual to $z$ and $r$ to $y$.
They equal $2(h_1+h_5+h_6)$ and $-3(h_1+h_5+h_6)$.
All the other coefficients vanish. Hence the displayed expressions
are zero.

\emph{The second map.}
Now let $h_i$ denote the coefficients of $B$. Taking $p=[a,b]$
gives $h_5=h_6$ by the same interchange. Contract the second
letter with $p$ and then, in a separate sum, the third with $q$.
The two Jacobi sums are
\begin{align*}
 0=\sum_i B(a,e_i,c;e^i,q)
   &=(h_1+h_5+3h_3)q(a)c+(h_2+h_6+3h_4)q(c)a,\\
 0=\sum_i B(a,b,e_i;p,e^i)
   &=(h_1+h_5+3h_2)p(a)b+(h_3+h_6+3h_4)p(b)a.
\end{align*}
It follows that $h_2=h_3$ and $h_1+h_5+3h_2=0$. Hence
\[
  2B(z,x,z;q,q)+B(z,z,x;q,q)-B(x,z,y;r,q)
      =\big(2(h_2+h_5)+h_1+h_3-h_6\big)x=0.
\]

Finally set $h=N_zx=[z,r]$. From $t(x,y)=[x,q]*q$ we have
\[
 [s]\,t(y+sh,x)=[h,q]*q+[y,[x,h]]*q+[y,q]*[x,h].
\]
Apply $(\ad z)^2$ to $[x,q]*q$ and subtract this expression.
Using $\ad h=[\ad z,[\ad z,\ad x]]$, its image under $\lambda$
is the sum of the two vanishing expressions for $A$ and $B$
above. This proves \eqref{eq:wordP}.
\end{proof}

\subsection{Two operations on products of singletons}
For the rest of this section write $[u,v]$ also for a formal Lie word
representing the Poisson bracket. Denote multiplication by a singleton
$a$ by $M_a$. Define $M_{[a,b]}$ on products of $r\ge2$ singletons by
replacing a pair $uv$ by $B_{ab}(u,v)$. On $r\ge3$ singletons put
\[
        \partial_a(u_1\cdots u_r)
        =\sum_{i=1}^r M_{[a,u_i]}
               (u_1\cdots\widehat u_i\cdots u_r).
\]
For now the source is the space of free singleton products.
The values in $E$ are independent of the pair by Lemma~\ref{lem:local}.
Two disjoint pairs can be compared by first choosing one position from
each.

\begin{lem}\label{lem:basic}
These operations are well-defined on $\ov E$. They represent
multiplication by $\{a,b\}$ and bracketing with $a$ in $U$, respectively.
They are equivariant for the $D$'s acting also on their indices and
satisfy
\begin{align}
  \partial_aM_b+\partial_bM_a&=D(a,b) &&(r\ge2),\label{eq:sum}\\
             [\partial_a,M_b]&=M_{[a,b]} &&(r\ge3),\label{eq:comm}\\
      [M_{[a,b]},M_{[c,d]}]&=0 &&(r\ge2).\label{eq:smallcomm}
\end{align}
\end{lem}
\begin{proof}
\emph{The relations in $R$.}
Write $D(h)=\sum_iD(u_i,v_i)$ for a sum of pairs $h=\sum_i u_i v_i$.
By \eqref{eq:Btwo} and skew symmetry we have, for any nonempty product
$P$ of singletons,
\[
        M_{[a,u]}(vP)+M_{[a,v]}(uP)=-D(u,v)a\cdot P .
\]
In particular for two positions we have
\begin{equation}\label{eq:group}
          \partial_a M_b h=M_{[a,b]}h-bD(h)a .
\end{equation}
For $h\in R$ the first term on the right is zero in $\ov E_2$
by \eqref{eq:squareM} and $D(h)=0$ by Lemma~\ref{lem:D}.
On a longer product we may use the two positions of $h$ for
$M_{[a,b]}$. In $\partial_a$ the terms hitting $h$ sum to zero
by the grouping formula. With at least three other factors the
remaining terms can leave $h$ intact. With just two, group their
terms by the same formula. Thus both operations are defined on $E$
with values in $\ov E$.

\emph{The derivative on $T_3$.}
Already on free products the two terms hitting the added letter
in \eqref{eq:sum} cancel. The terms hitting any given $u$ combine
by \eqref{eq:Btwo} to give $D(a,b)u$ times the remaining factors.
There is at least one such factor even at $r=2$. Every inner
derivation $\delta=\nabla_{ab}$ sends $T_2$ into $T_2$, by taking
the coefficient of $s$ in $\tau(x+s\delta x,y+s\delta y)$.

For $h\in T_2$ it follows that
$\partial_aM_bh+\partial_bM_ah=0$ in $\ov E_2$.
After removing the parameters, the map
$(a,b)\mapsto\partial_a(h\w b)$ is therefore symmetric in the two
ordinary letters. Apply this to the polarization of
$\partial_a\chi(x,y)$ in two groups of three ordinary letters.
By \eqref{eq:six} any one of the second group can be put in the
position $b$. Since $\chi(y,x)=-\chi(x,y)$ the same holds for
the first group. Hence the polarized value is fixed by interchanging
$a$ with any of the six letters. It is symmetric in all seven
letters, but changes sign on exchanging the groups. It is zero.
By Lemma~\ref{lem:six}, $\partial_a T_3=0$ in $\ov E_2$.

\emph{The multiplier on $T_2$.}
Work on ordinary letters. We claim that
\[
        F(x,y,z)=N_z t(x,y)\equiv0\pmod{D_0}.
\]
In \eqref{eq:group} take $h=\tau(x,y)$ and take two even copies
of $z$ for $a,b$. The left side is zero by the preceding paragraph.
With parameters ordered as the two positions of $h$ followed by
$a,b$, the first term gives $\kappa\mathcal M_z(h)/8$ upon taking
the commutator. The product $bD(h)a$ gives
$[[t(x,y),z],z]/4$. Indeed the order of the four parameters
is then $(4,1,2,3)$, so the coefficient in the exterior product is
$-z\w[t(x,y),z]/4$. Thus
\begin{equation}\label{eq:FF}
 2F(x,y,z)\equiv\kappa\mathcal M_z(\tau(x,y))
    \equiv-\tfrac12\kappa\mathcal M_z\mathcal M_y(x^2\w x)
                                                    \pmod{D_0}.
\end{equation}
Here we have used \eqref{eq:squareM} twice, without assuming
that the multiplier preserves $T_2$.

In the quotient by $D_0$, \eqref{eq:wordC} now gives symmetry of
$F$ in $y,z$. Adding multiples of $x$ to $y$ leaves $F$ unchanged,
and hence so does adding them to $z$. In particular
\[
      F(x+sy,y,y)=s^{-4}F(x+sy,x,x)=0.
\]
Indeed the first member is polynomial in $s$, while the middle
member has only strictly negative powers. Polarizing $F(x,y,y)=0$
and using symmetry shows that adding a multiple of $y$ to $z$
also leaves $F$ unchanged. Indeed
$0=[s]F(x,y+sz,y+sz)=2[s]F(x,y,y+sz)$, so the cross term
in $F(x,y,z+sy)$ is zero. Since $F$ has degree two in each of
$y,z$, linear changes in these letters act by the square of the
determinant.

Take three independent letters for $x,y,z$ and work in their
tensor algebra. If the class of $F$ in degree seven modulo $D_0$
were nonzero, the preceding invariances would make it a highest
weight vector of weight $(3,2,2)$. This representation is
$(\det V)^2\otimes V$ for $V=\langle x,y,z\rangle$. By complete
reducibility there would be an equivariant map $\lambda$ as in
Lemma~\ref{lem:contraction} vanishing on $D_0$ in degree seven
and nonzero on $F$. This contradicts \eqref{eq:wordP}, since
$[s]\,t(y+sN_zx,x)\in D_0$. Substitution proves the claim in $A$.

By \eqref{eq:FF} and polarization, $M_{[a,b]}$ kills $T_2$ in
the quotient. In a product we may use these two positions. The
higher products of $T_2$ require no further check for $\partial_a$
by \eqref{eq:ann}. Thus both operations pass to $\ov E$.
Equation \eqref{eq:smallcomm} follows by polarizing \eqref{eq:wordC}
in the two pairs and leaving extra singletons untouched.
In \eqref{eq:comm} all terms cancel except the one hitting $b$.
Equivariance follows by applying the derivation rule to each $D$ in
the formulas. The interpretation in $U$ follows from \eqref{eq:replace}.
\end{proof}

\subsection{Multiplication by a Lie word}
A Lie word of length $m$ has weight $2-m$. Thus if the answer has
weight at least two, the input has weight at least $m$. We construct
the operators on precisely this range, writing $|u|=m$ for the
number of singleton inputs of $u$.
\begin{equation}\label{eq:range}
               M_u:\ov E_r\to\ov E_{r+2-m}\qquad(r\ge m).
\end{equation}
First on right-nested words put
\begin{equation}\label{eq:rec}
             M_{[a,v]}=[\partial_a,M_v]\qquad(|v|\ge2).
\end{equation}
Both terms are defined on the whole range \eqref{eq:range}.
For general words use the expansion
\begin{equation}\label{eq:left}
 M_{[[u,v],w]}=M_{[u,[v,w]]}-M_{[v,[u,w]]}.
\end{equation}
Here is an explicit model for this expansion before imposing
antisymmetry. On the space $T^+(X)$ of nonempty tensors in abstract
letters $X$, read $a_1\cdots a_l$ as a right-nested word. Write
$\lambda(a_1\cdots a_l)$ for the corresponding nested commutator
inside the tensor algebra, with $\lambda(a)=a$. Use the formal
bracket $[u,v]=\lambda(u)v$ with concatenation on the right.
Since $\lambda(av)=[a,\lambda(v)]_{\rm ass}$, where the subscript
denotes the associative commutator, left concatenation by a letter
induces its adjoint action after applying $\lambda$. Taking iterated
commutators of these actions gives
\[
          \lambda(\lambda(u)v)=[\lambda(u),\lambda(v)]_{\rm ass}.
\]
This proves the left Leibniz rule \eqref{eq:left} in the model.
On the free associative algebra of operator symbols $M_v$, linear
in $v$, take the formal derivations $\delta_u M_v=M_{[u,v]}$.
The left Leibniz rule gives
$\delta_{[u,v]}=[\delta_u,\delta_v]$ on generators, hence on products.
The operation of $\delta_a$ on a nonsingleton symbol thus corresponds
to \eqref{eq:rec} wherever the latter is defined. Antisymmetry of the
resulting operators on $\ov E$ still requires proof.

\begin{lem}[Multiplication and interchange]\label{lem:operators}
The operators \eqref{eq:range} respect the Lie relations.
They commute with $M_b$ on inputs of weight $r\ge m$.
Two words $u,v$ of lengths at least two give commuting operators on
inputs of weight $r\ge |u|+|v|-2$.
For any word $u$, including a singleton, and $r\ge |u|$ we have
\begin{align}
 M_{[a,u]}M_b+M_{[b,u]}M_a&=M_{D(a,b)u},                  \label{eq:slA}\\
 M_{[u,a]}M_b+M_{[u,b]}M_a&=-M_{D(a,b)u}.                 \label{eq:slB}
\end{align}
Here $D(a,b)u$ means the derivation on the leaves. When $u$ is a
singleton, the right side acts by singleton multiplication.
\end{lem}
\begin{proof}
For length two use skew symmetry and \eqref{eq:slide}. When $u$ is
a singleton, \eqref{eq:Btwo} applied to $b,v$ and $a,v$ gives
\[
 B_{au}(b,v)+B_{bu}(a,v)=vD(a,b)u.
\]
This proves \eqref{eq:slA} and \eqref{eq:slB} even on one further
singleton. Extra singletons can be left untouched. Equivariance
$[D(a,b),M_u]=M_{D(a,b)u}$ follows inductively from
Lemma~\ref{lem:basic} and the commutator rule.

Proceed by induction, constructing length $m\ge3$ when the Lie
relations and commutation with a singleton are known up to $m-1$,
and the slide identities are known up to $|u|=m-2$.

\emph{Two shorter words.}
For lengths between $2$ and $m-1$, use induction on their sum.
For two words of length two use \eqref{eq:smallcomm}. Otherwise
take words $p$ of length $l$
and $[c,t]$ of length $q\ge3$. On $r\ge l+q-2$ singletons isolate
one of them as $b$. By the first slide identity and commutation with
a singleton,
\[
 [M_p,M_{[c,t]}]M_b+[M_p,M_{[b,t]}]M_c
                       =[M_p,M_{D(c,b)t}]=0 .
\]
Here $r-1\ge l$ for moving $M_p$ past a singleton. After applying
$M_p$ to the other $r-1$ singletons there remain at least $q-1=|t|$,
so the slide identity is still available. The final commutator
vanishes by the shorter sum. Thus the first term is alternating
between $c$ and any one input singleton and symmetric in all input
singletons. There are at least two of the latter. The braid relation
forces zero, proving commutation.

\emph{One new word and a singleton.}
For $|v|=m-1$ and $r\ge m$ we have
\[
 [[\partial_a,M_v],M_b]
   =[\partial_a,[M_v,M_b]]-[M_v,[\partial_a,M_b]]
   =-[M_v,M_{[a,b]}]=0 .
\]
The first term vanishes also after differentiating the input since
$r-1\ge m-1$. For the second we have $r+3-m\ge3$ after $M_v$, so
\eqref{eq:comm} applies. The last equality uses the preceding
commutation of two shorter words.
For $|u|=m-1$ the left side of \eqref{eq:slA} becomes
\[
     (\partial_a M_b+\partial_b M_a)M_u
       -M_u(\partial_a M_b+\partial_b M_a)
                  =[D(a,b),M_u] .
\]
We moved the singletons before the first application of $\partial$.
Thus \eqref{eq:sum} suffices even when $M_u$ has output weight two.

\emph{Differentiating the second identity.}
Consider \eqref{eq:slB} for a word of length $s$. The two sides
change the weight by $2-s$. After $j\ge1$ formal differentiations
we want the identity on inputs $r\ge s+j$. Before the last derivative
the output has weight $r+3-s-j\ge3$. Each term is a nonsingleton
multiplier, a product of two such multipliers, or one following a
singleton multiplier. The nonsingleton multipliers never increase
the weight. Thus for $r\ge3$ the last derivative is the actual
commutator with $\partial_c$. In particular, a singleton multiplier,
when present, is on the far right, where \eqref{eq:comm} applies.
Both orders in this commutator are defined since $r-1\ge s+j-1$.

It remains to take $(s,j,r)=(1,1,2)$. On $P=ef$ the formal
derivative of \eqref{eq:slB} for the singleton $u$ is the sum
\begin{equation}\label{eq:smallslide}
 \big(M_{[c,[u,a]]}M_b+M_{[c,[u,b]]}M_a
   +M_{[u,a]}M_{[c,b]}+M_{[u,b]}M_{[c,a]}+M_{[c,D(a,b)u]}\big)P .
\end{equation}
Expand the first two multipliers by \eqref{eq:rec}. Put
$v=D(a,b)u$ and $w=D(e,f)c$. By \eqref{eq:slB} for a singleton,
the terms starting with $\partial_c$ give $-\partial_c M_v P$.
By \eqref{eq:group} we have
\[
        (M_{[c,b]}-\partial_c M_b)P=bw .
\]
Use this also with $b$ replaced by $a$ and $v$. The whole sum is
\[
         M_{[u,a]}(bw)+M_{[u,b]}(aw)+vw=0
\]
by the same singleton identity. Throughout this calculation,
$\partial_c$ acts only on weight three. This proves the differentiated identities in the
full range, including linear combinations of iterated derivatives
such as $\delta_t$.

Write $u=[c,t]$. Apply $\delta_c$ to \eqref{eq:slB} for $t$ and
subtract $\delta_t$ applied to the same identity for $c$.
Besides the desired two terms, the left side has
\[
        [M_{[t,a]},M_{[c,b]}]+[M_{[t,b]},M_{[c,a]}],
\]
which vanishes by the commutation for lengths $m-1,2$ on inputs of weight
at least $m-1$. The right side is
\[
      -M_{[c,D(a,b)t]}+M_{[t,D(a,b)c]}=-M_{D(a,b)[c,t]}
\]
by antisymmetry at length $m-1$. This proves \eqref{eq:slB}.

\emph{Antisymmetry.}
Let $Z(u,v)=M_{[u,v]}+M_{[v,u]}$.
The sum of the two slide identities shows that $Z(a,u)M_b$ is
alternating in $a,b$. Since $b$ is any one of the symmetric input
singletons, the same braid argument gives $Z(a,u)=0$ on inputs
of weight at least $m$ when $|u|=m-1$. For general branches,
\[
              Z([a,v],u)+Z(v,[a,u])=\delta_a Z(v,u)=0 .
\]
The last equality uses shorter total length, where the terms are
individual multipliers of length at least two and the commutator with $\partial_a$
is defined in the required range. Shortening the first branch proves
antisymmetry for every split. Together with \eqref{eq:left} it gives
Jacobi. This also accounts for relations inside a word. A Lie relation
inside a left branch is killed by $\lambda$,
since the associative commutator is a Lie bracket. On the right
the relation has smaller length and we apply successive commutators
with the $\partial_a$. Each added letter raises the required input
weight by one. This completes the induction.
\end{proof}

\subsection{The inverse map}
\begin{proof}[Proof of Theorem~\ref{thm:inverse}]
For a formal Poisson monomial of weight $r\ge2$ in the free
Poisson algebra on the $Y_a$, first multiply the singletons in
$\ov E$. Apply the operators $M_u$ for all remaining Lie words.
Before applying a word of length $l$ we have weight at least
$r+l-2\ge l$. Before two consecutive words of lengths $l,q$ we
have weight at least $r+l+q-4\ge l+q-2$. Lemma~\ref{lem:operators}
therefore makes the result independent of all choices. Denote the
map by $\psi_r$.

For $r\ge3$ one has
\[
          \psi_{r-1}(\{a,f\})=\partial_a\psi_r(f).
\]
Move $\partial_a$ past the nonsingleton multipliers using
\eqref{eq:rec}, and use Lemma~\ref{lem:basic} on the initial product.
For a monomial containing a factor $R$ outside all brackets the
initial product vanishes. For a factor $D(a,b)c-\{ab,c\}$ outside
all brackets, hold the other nonsingleton multipliers until the end.
There is at least one further singleton since the total weight is
at least two. Equation \eqref{eq:slA} with $|u|=1$ now gives zero.
These verifications extend to iterated brackets of either relation
by successively writing
$\{a,Z\}f=\{a,Zf\}-Z\{a,f\}$ in total-even notation.
If the left hand side has weight $r$, the first product $Zf$ has
weight $r+1\ge3$ and the second $Z\{a,f\}$ has weight $r$.
Thus induction on the number of brackets applied to the relation,
simultaneously in all weights $r\ge2$, kills both terms. Such products span the Poisson ideal, since stability under
bracketing with letters implies stability under all brackets by
Jacobi and the Leibniz rule.
Consequently $\psi_r$ factors through $U_r$. On pure singleton
products the composite from $\ov E_r$ is the identity. Surjectivity
was proved in Lemma~\ref{lem:onto}, and \eqref{eq:ann} gives the
kernel statement.
\end{proof}

\section{Reduction to squares of commutators}\label{sec:tor}

We return to the proof of Theorem~\ref{thm:main}. First we show
that $S_r=0$ for $r\ge5$. Theorem~\ref{thm:descent} then gives
$E=G$ in all lengths and a natural surjection $S_4\to\Delta$.
We shall show that every class in $S_4$ has a representative
in $T_2\otimes S^2 A$.

\subsection{Koszul exactness}
Regard $U$ as a right $F$-module by $a\mapsto Y_a$. In the complex
\eqref{eq:kdiff} distinguish the weight $r$ of the coefficient from
the total weight $r+i$. A negative symmetric or exterior power is zero.

\begin{prop}\label{prop:kos}
For $r\ge2$ and $i\ge0$ the following sequence is exact in the middle.
\begin{equation}\label{eq:linear}
 U_{r-1}\otimes S^{i+1}A\xrightarrow{d}
 U_r\otimes S^i A\xrightarrow{d}U_{r+1}\otimes S^{i-1}A .
\end{equation}
\end{prop}
\begin{proof}
\emph{The letters of $V$.}
First take the differential involving only the original letters.
Transpose as in Section~\ref{sec:forms}. Before transposition the
symmetric power in \eqref{eq:kdiff} is the super exterior power of
odd generators. The sign for moving an entry past $j-1$ other entries
cancels $(-1)^{j-1}$. After transposition the letters of $V$ are even,
so their Koszul positions form ordinary exterior powers of $V_y$.
They act by multiplication by $y_i$ in both filtrations of
Theorem~\ref{thm:embed}.

For a $1$-regular bundle $\cD$ on $P$ the module
$\bigoplus_{s\ge1}H^0(P,\cD(s))$ over $\Sym(V_y)$ has a linear
resolution starting in degree one. Indeed, $\cD(1)$ is $0$-regular.
Evaluate on sections, twist the kernel by one and repeat. Each kernel
before the twist is $1$-regular, so the sequences stay exact on
sections after any nonnegative twist. The generators in step $j$
have degree $1+j$. In particular for $r\ge2$,
\begin{align}
 H^0(\cD(r-1))\otimes\Lambda^{j+1}V_y
 &\longrightarrow H^0(\cD(r))\otimes\Lambda^j V_y\notag\\
 &\longrightarrow H^0(\cD(r+1))\otimes\Lambda^{j-1}V_y
                                                         \label{eq:short}
\end{align}
is exact in the middle, since $r+j>1+j$. Apply this with
$\cD=\cD_{\mathbf m}$ from \eqref{eq:sectionsD}.

\emph{Lifting a boundary.}
For $r\ge3$ all three spaces of sections in \eqref{eq:short} occur
in the associated graded of $U^{\mathrm t}$ by
Theorem~\ref{thm:embed}. For $r=2$ we have to lift the first term
from sections of weight one. Write $b,h,q$ as in \eqref{eq:lengths}
and $k=1+\sum_l(l-2)m_l$. Since $k\ge1$, the generation assertion in
Proposition~\ref{prop:differentials}, followed by the Lie and
symmetric projections, gives a surjection
\[
     \eta:B^{\mathrm t}_k\otimes\mathscr W^{\otimes q}
                \longrightarrow H^0(\cD_{\mathbf m}(1)).
\]
Here $\mathscr W$ is the space of weight-one generators of $B^{\mathrm t}$
in Section~\ref{sec:forms}. Express the coefficients in $B^{\mathrm t}_k$
as products of these generators. For a tensor $u$ lift the generators,
including the $q$ entries in the Lie words, by the symmetrized Jordan
lift of Proposition~\ref{prop:upper}. Take the same brackets and
products with the transposition signs. This gives an element
$\ell(u)\in U_1^{\mathrm t}$.

Write $\sigma_{b,h}$ for the symbol obtained by taking first the
part with $b$ brackets and then the part with $h$ nonsingleton factors.
For every original letter $y_a$ we have
\begin{equation}\label{eq:multlift}
                   \sigma_{b,h}\big(y_a\ell(u)\big)=y_a\eta(u).
\end{equation}
Indeed multiplication by $y_a$ adds a singleton and no bracket.
The resulting expression has at least $b$ brackets. In that graded
piece it is the expression on closed forms with at least $h$
nonsingleton factors. We are now in weight two, where both
identifications in Theorem~\ref{thm:embed} hold. Thus one choice of lift
works simultaneously for all the letters in a Koszul boundary.
The lift $\ell(u)$ may depend on the chosen expression for the
section. Only the products in \eqref{eq:multlift} are prescribed.

Take the leading part of a cycle, lift a preimage under the first
map in \eqref{eq:short}, and subtract its boundary. This removes the
given part for all $\mathbf m$ with the same $b,h$. Continue in order
of increasing $b$ and, for each $b$, increasing $h$. Both are bounded
in any fixed ordinary degree.

\emph{All the generators.}
Split $A$ into $V$ and the part of ordinary degree at least two.
Of the $i$ Koszul positions take the largest number $l$ coming from
the latter part. In that component the cycle condition involves just
the letter differential with $j=i-l$, since removing any other entry
decreases $l$. Put the letter positions first and use the preceding
argument, leaving the other $l$ entries unchanged. The extra terms
of the lifted boundary have fewer than $l$ such entries. Descending
on $l$ and transposing back gives \eqref{eq:linear}.
\end{proof}

\subsection{Two polarization maps}
The kernels $T_2$ and $T_3$ in Theorem~\ref{thm:inverse} are related
by exterior multiplication. We use this map here to treat length
five and in Section~\ref{sec:trace} to prescribe a letter in a cyclic word.

It will be useful to separate the input positions from the Jordan
words substituted in them. For a vector space $P$ let
$\mathcal W_5(P)$ and $\mathcal W_6(P)$ be
the spans of $\tau(x,y)$ and $\chi(x,y)$, respectively, with
$x,y\in P$ in the exterior quotient \eqref{eq:R} for $\SJ(P)$.
These functors are homogeneous of degrees five and six. In forming
them we use letters of $P$ as the inputs. When $P=A$ we can then
evaluate Jordan words in those letters by the multiplication in $A$.
Writing $W_5=\mathcal W_5(A)$, $W_6=\mathcal W_6(A)$ we obtain surjections
\begin{equation}\label{eq:schur}
                \alpha:W_5\longrightarrow T_2,\qquad
                \beta:W_6\longrightarrow T_3 .
\end{equation}
Exterior multiplication gives $p:\mathcal W_5(P)\otimes P\to\mathcal W_6(P)$
by \eqref{eq:six}. Thus $\beta p(w,a)=\alpha(w)\w a$. We will use two
properties of $p$.

\begin{lem}\label{lem:Pieri}
On six distinct letters, every multilinear element of $\mathcal W_6(P)$
can be written as $p(w,x_i)$ for any prescribed letter $x_i$, with
$w$ multilinear on the other five letters. For $j=2,3$ the map
\begin{equation}\label{eq:polarD}
\begin{aligned}
 d_0:\mathcal W_5(P)\otimes S^jP&\longrightarrow
                    \mathcal W_6(P)\otimes S^{j-1}P,\\
 w\otimes a_1\cdots a_j&\longmapsto
       \sum_{i=1}^j p(w,a_i)\otimes\prod_{l\ne i}a_l
\end{aligned}
\end{equation}
is onto. Consequently $d:T_2\otimes S^j A\to T_3\otimes S^{j-1}A$ is onto.
\end{lem}
\begin{proof}
Polarize $\chi(x,y)$ in its two groups of three letters. Since
$\chi(y,x)=-\chi(x,y)$, we may put $x_i$ in the second group.
Now use \eqref{eq:six} with $v=x_i$ and polarize in the remaining
five positions.

For the second assertion fix $x\in P$. Map $S^2P$ to $\mathcal W_5(P)$
by $y^2\mapsto\tau(x,y)$, and $S^3P$ to $\mathcal W_6(P)$ by
$y^3\mapsto\chi(x,y)$. These maps are defined by polarization.
By \eqref{eq:six}, the map $d_0$ on these images is induced by
\[
 S^2P\otimes S^jP\longrightarrow S^3P\otimes S^{j-1}P,\qquad
 u\otimes a_1\cdots a_j\longmapsto
        \sum_i ua_i\otimes\prod_{l\ne i}a_l .
\]
To see surjectivity work first over $\mathbb R$ in finite dimension.
Use variables $X_i,Y_i$ for the two symmetric powers. The map is
$L=\sum_i X_i\partial_{Y_i}$. With monomials orthogonal and squared
norms $\|X^\mu Y^\nu\|^2=\mu!\nu!$, its adjoint is
$L^*=\sum_iY_i\partial_{X_i}$. On bidegree $(3,j-1)$,
\[
           \|L^*h\|^2-\|Lh\|^2
              =\langle[L,L^*]h,h\rangle=(4-j)\|h\|^2 .
\]
Thus $L^*$ is injective for $j=2,3$. The matrix of $L$ is integral,
so the rank is the same over every field of characteristic zero.
Take the union over finite-dimensional subspaces and vary $x$. The
images of the cubic maps span $\mathcal W_6(P)$. Finally apply
\eqref{eq:schur} with $P=A$.
\end{proof}

\begin{prop}\label{prop:shapes}
The functors $\mathcal W_5(P)$ and $\mathcal W_6(P)$ are the Schur
functors of shapes $(3,2)$ and $(3,3)$, respectively.
\end{prop}
\begin{proof}
Take two independent letters $x,y$. The vector $\tau(x,y)$ is fixed by $y\mapsto y+cx$, has weight $(3,2)$,
and maps to the nonzero polynomial $[x,[x,y]^2]$. The vector
$\chi(x,y)$ transforms by the cube of the determinant on the two
letters. It is nonzero since $[x,[x,y]^2]\circ y$ has symbol
$2\chi(x,y)$ in $G_3$ and trace
\[
   -\tr([x,y]^3)=3\big(\tr(xxyxyy)-\tr(xxyyxy)\big)\ne0 .
\]
The two words are cyclically distinct and the part of $\cF_2T$
negated by reversal is $D$, of trace zero. Each functor is spanned by
the images of the indicated highest weight vector. This gives the two
shapes by complete reducibility. In dimension at most one both
functors vanish.
\end{proof}

\begin{thm}[Jordan filtration]\label{thm:high}
We have $S_r=0$ for $r\ge5$. In particular $E=G$ and there is a
natural surjection $S_4\to\Delta$.
\end{thm}
\begin{proof}
By Proposition~\ref{prop:coords} take a cycle in
$E_{r-2}\otimes S^2 A$. In $U_{r-2}\otimes S^2 A$ it is a boundary
by Proposition~\ref{prop:kos}. Its preimage in $U_{r-3}\otimes S^3 A$
lifts to $E_{r-3}\otimes S^3 A$ by Lemma~\ref{lem:onto} since
$r-3\ge2$. Subtract the differential of this lift. By
Theorem~\ref{thm:inverse} the remainder is zero for $r\ge6$ and lies
in $T_3\otimes S^2 A$ for $r=5$. In the latter case apply
Lemma~\ref{lem:Pieri} with $j=3$. Theorem~\ref{thm:descent} gives
the remaining assertions.
\end{proof}

\subsection{Reducing a cycle}
We use the brackets of weight zero to reduce the first factor of
a cycle in $Z$ to the kernel $T_2$. For $a,b\in A$ put
$m_{ab}=\{Y_a,Y_b\}$.
\begin{lem}\label{lem:zero}
The algebra $U_0$ is generated by the $m_{ab}$ and the unit. Also
$U_1$ is the linear span of $U_0Y_A$.
\end{lem}
\begin{proof}
Use the even arguments of Section~\ref{sub:even}. A Lie factor of
length $l\ge2$ has weight $2-l$. Assign $l-2$ singletons to each
such factor. In weight zero this uses all the singletons, and in
weight one it leaves just one. It suffices to show that a factor
together with its assigned singletons belongs to the algebra $N_0$
generated by the binary brackets. We induct on $l$.

The case $l=2$ is immediate. For $l=3$ put
$F(d,a,b,c)=d\{a,\{b,c\}\}$. Then
\begin{align*}
 F(d,a,b,c)+F(a,d,b,c)
    &=\{da,\{b,c\}\},\\
 F(d,a,b,c)+F(b,a,d,c)
    &=\{a,D(d,b)c\}-\{a,d\}\{b,c\}-\{a,b\}\{d,c\}.
\end{align*}
Both right hand sides lie in $N_0$. For the first apply Jacobi to let
$D(d,a)$ act on $b,c$. Hence modulo $N_0$ the value of $F$ changes
sign on interchanging $d,a$ or $d,b$. It is already skew in $b,c$.
It is therefore alternating, and Jacobi gives $3F\equiv0$.

For $l\ge4$ use a right-nested word $\{a,v\}$. For each assigned
singleton $d$ we have
\[
                 d\{a,v\}+a\{d,v\}=\{da,v\}=D(d,a)v .
\]
On multiplying by the other $l-3$ singletons, the right side is in
$N_0$ by induction, since $D(d,a)$ acts on the leaves of $v$. Thus
modulo $N_0$ interchanging $a$ with any assigned singleton changes the
sign. Interchanging two of the assigned singletons fixes the product.
There are at least two of them, so the braid relation gives zero.
\end{proof}

\begin{prop}\label{prop:red}
Under the isomorphism of Proposition~\ref{prop:coords} the map
\begin{equation}\label{eq:surjT}
 \ker\big(d:T_2\otimes S^2 A\longrightarrow T_3\otimes A\big)
                    \longrightarrow S_4
\end{equation}
is onto.
\end{prop}
\begin{proof}
Write $\pi$ for the projection from $E_2\otimes S^2 A$ to
$U_2\otimes S^2 A$ on the first factor. By
Proposition~\ref{prop:kos}, $\pi Z\subset d(U_1\otimes S^3 A)$.
We prove that
\begin{equation}\label{eq:projH}
                 d(U_1\otimes S^3 A)=\pi(H+\cJ).
\end{equation}
The inclusion from right to left follows from $H+\cJ\subset Z$.

\emph{Reduction to two letters.}
By Lemma~\ref{lem:zero} the elements
$m_{a_1a_2}\cdots m_{a_{2k-1}a_{2k}}Y_{a_{2k+1}}$ span $U_1$.
Filter this space by the number $k$ of brackets in this expression. By
the defining relations of $U$,
\[
               m_{ab}Y_c-m_{ac}Y_b=Y_{\nabla_{cb}a}.
\]
Thus modulo the preceding step we can interchange the last input
with any of the others. Polarization and induction show that
$U_1$ is spanned by $m_{xx}^kY_x$, $k\ge0$.

Identify $E_2$ with $D$ by Lemma~\ref{lem:D}. Put
\[
       C_k(x,y)=\big((\ad x)^{2k+1}y\big)\otimes y^{\odot2}.
\]
Indeed $(\ad x)^2u=4\nabla_{ux}x\in A$ for $u\in A$. Multiplying
$Y_{\nabla_{ux}x}=m_{xx}Y_u-m_{ux}Y_x$ by $Y_x$ gives
\[
 d(m_{xx}^kY_x\otimes y^{\odot3})
       =3m_{xx}^kY_xY_y\otimes y^{\odot2}
       =\frac{3}{4^k}\pi C_k(x,y).
\]
It remains to put $C_k(x,y)$ in $H+\cJ$.

\emph{The cubic commutator.}
Write $B(a,b;c,d)=[a,b]\otimes(c\odot d)$ in this proof.
Modulo $H$ we have
\[
        B(a,b;c,d)+B(a,c;b,d)+B(a,d;b,c)\equiv0 .
\]
In particular $C_0(x,y)\in H$. Put $X=x^2,\ Y=y^2,\ t=x\circ y$
and $T'=B(X,Y;x,y)$. Since $[X,x]=[Y,y]=0$, the rule gives
\begin{align*}
 B(X,y;x,Y)&\equiv B(x,Y;X,y)\equiv-T',&
 B(x,y;X,Y)&\equiv T',\\
 J(X\w x,Y\w y)&\equiv4T',&
 B(X,y;t,y)&\equiv B(y,t;X,y)\equiv T'/2 .
\end{align*}
In the last step we used $[y,t]=-[x,Y]/2$. Both $X\w x$ and
$Y\w y$ belong to $R$. Expanding the cubic commutator gives
\[
 C_1(x,y)=4B(x^3,y;y,y)-6B(X,t;y,y)
       \equiv12B(X,y;t,y)\equiv6T'\pmod H.
\]
Thus $C_1(x,y)\in H+\cJ$.

\emph{Higher odd commutators.}
Let $P,Q$ be associative left and right multiplication by $x$.
They commute. For $k\ge1$ write $d=2k-2$ and put
$h_i=\sum_{j=0}^i P^{i-j}Q^j$, $h_{-1}=0$. The products
$h_i h_{d-i}$ span the symmetric polynomials of degree $d$ in $P,Q$.
Indeed for $0\le i\le d/2$ their successive differences are
\[
       h_i h_{d-i}-h_{i-1}h_{d-i+1}=(PQ)^i h_{d-2i},
\]
which form a triangular basis. Apply this to $(P-Q)^d$ and multiply
by $(P-Q)^3$. Thus $(P-Q)^{2k+1}$ is a linear combination of
\[
             (P-Q)(P^{i+1}-Q^{i+1})(P^{d-i+1}-Q^{d-i+1}).
\]
These are products of three commuting adjoint operators. Polarize
$C_1$ in $x$ and substitute $x,x^{i+1},x^{d-i+1}$. All the powers
belong to $A$ and the six orders of the operators agree. This proves
$C_k(x,y)\in H+\cJ$ for all $k$, establishing \eqref{eq:projH}.

Given $z\in Z$, we may now subtract an element of $H+\cJ$ with
the same image under $\pi$. The remaining cycle has coefficients
in $T_2$ by Theorem~\ref{thm:inverse}. This proves \eqref{eq:surjT}.
\end{proof}

\section{Glennie's identity and cyclic words}\label{sec:trace}

By Proposition~\ref{prop:red} our cycles have coefficients in the
span of the $[x,[x,y]^2]$. We shall associate a derivation to each
such coefficient and to its Jordan product with a further element
of $A$. The latter step introduces the cube of a commutator.
Here we use Glennie's identity. The main point is to prove that
the derivation depends only on the skew element it represents.

\subsection{Skew elements}
Recall the commutator map $\kappa$ of Section~\ref{sub:local}.
Identify $T_2$ with $\kappa(T_2)=D_0$, so that $\alpha$ takes values
in $D_0$. In $T$ put
\[
 D_0=\langle[x,[x,y]^2]:x,y\in A\rangle,\qquad
 M=D_0+A\circ D_0 .
\]
Write $L_a h=a\circ h$ also for $h\in T$.

\begin{lem}\label{lem:skew}
The map taking half the length-three symbol induces $M/D_0\simeq T_3$.
Moreover
\begin{equation}\label{eq:skew}
 M\cap D=D_0,\qquad [M,A]\subset A,\qquad L_aM\subset M,\qquad
                    (L_bL_a-L_{a\circ b})M\subset D_0 .
\end{equation}
\end{lem}
\begin{proof}
The length-two symbol of $[x,[x,y]^2]$ is $2\tau(x,y)$. Its product
with $a$ under $\circ$ has length-three symbol $2\tau(x,y)\w a$,
since interchanging lengths two and one gives sign $+1$. This shows
that the image of $M$ is $T_3$ under half the symbol. The kernel is
$M\cap D$, as reversal negates $M$ and the negative part of
$\cF_2T$ is $D$.

For $h\in M$ the length-four symbol of $[h,a]$ vanishes by
\eqref{eq:ann}. This commutator is fixed by reversal. The fixed
part of $\cF_3T$ in positive degrees is $A$, hence $[M,A]\subset A$.

To compute the kernel use the substitution $\theta$ of \eqref{eq:quant}.
Each $\theta(x_i)$ is fixed by the simultaneous changes $t\mapsto-t$ and
$z\mapsto(-1)^{|z|}z$ for a homogeneous Lie element $z$, since the
bracket was scaled by $2t^2$. Thus in the PBW basis the coefficients
of even monomials have even powers of $t$ and those of odd monomials
have odd powers. For $h\in D$ the lowest possible power is $-2$.
The odd part therefore starts at $-1$ or higher. The only obstruction
to $\theta(h)\in\mathscr P$ is the coefficient of $t^{-2}$ in the
even part, which is precisely the image of its length-two symbol in
$(\cP_C)_2$. By Theorems~\ref{thm:embed} and~\ref{thm:inverse},
\[
               h\in D,\quad \theta(h)\in\mathscr P
                              \quad\Longleftrightarrow\quad h\in D_0 .
\]
As $\mathscr P$ contains $\theta(A)$ and $\theta(D_0)$ and is closed
under $\circ$, it contains $\theta(M)$. This gives $M\cap D=D_0$.

Finally, for $h\in M$ we have
\[
                   L_bL_a h-L_{a\circ b}h=\tfrac14[[b,h],a].
\]
The right side belongs to $D$ and the left side maps into $\mathscr P$,
so the difference lies in $D_0$. Applying this first to $h\in D_0$
gives $L_b(A\circ D_0)\subset M$. Together with $L_bD_0\subset M$
this proves stability.
\end{proof}

\subsection{Lifting a derivation}
Put
\begin{equation}\label{eq:ext}
 \widehat A=J/(K\circ J+\langle G_8\rangle_T),\qquad N=\ker(\widehat A\to A).
\end{equation}
By Lemma~\ref{lem:root}, $N$ is the quotient of $\Delta$ by the
root splittings of the substitutions of $G_8$. It suffices to show
that $N=0$. Since $K\circ J$ is an ideal contained in $K$, we have
$N\circ \widehat A=0$. In particular a product of two
elements of $A$ can be evaluated in $\widehat A$ using arbitrary lifts.
The same holds for any Jordan monomial of degree at least two.

For $h\in D$ we have a derivation $\delta_h$ of $\widehat A$ given by
\begin{equation}\label{eq:inner}
                   \delta_{[a,b]}=4[L_a,L_b].
\end{equation}
Here $L_a,L_b$ act on $\widehat A$ by lifts of $a,b$. The formula is
well-defined by Lemma~\ref{lem:D}, since the relations $R$ give
the linearized Jordan identity in $\widehat A$. Commutators of multiplication
operators are derivations in any Jordan algebra. The derivation
$\delta_h$ kills $N$ and induces $a\mapsto[h,a]$ on $A$.

We wish to extend this construction from $D$ to $D+M$. Recall
$W_5,W_6,\alpha,\beta,p$ from \eqref{eq:schur}. To distinguish a
formula from its value put
\[
 \widetilde M=W_5\oplus(W_5\otimes A),\qquad [w;a]=w\otimes a,
\]
and define $e:\widetilde M\to M$ and $c:\widetilde M\to W_6$ by
\[
\begin{array}{c|cc}
 &w&[w;a]\\ \hline
 e&\alpha(w)&L_a\alpha(w)\\
 c&0&p(w,a).
\end{array}
\]
Thus $e$ is onto and $\beta c(u)$ is the class of $e(u)$ in $M/D_0$.

On $W_6$ define maps $\gamma$ to $T$ and $\widehat\gamma$ to the derivations
of $\widehat A$ by
\begin{equation}\label{eq:cube}
     \gamma\chi(x,y)=-[x,y]^3,\qquad
     \widehat\gamma\chi(x,y)=-C_{x,y}.
\end{equation}
For the second formula use \eqref{eq:gl} on $\widehat A$. Its value kills
$N$ and is independent of the lifts of $x,y$. It is a derivation
by polarization of $G_8=0$ in the last argument. Both formulas
are homogeneous of degree three in each letter and invariant
under $y\mapsto y+sx$. For $C_{x,y}$ the latter equality follows
also from Macdonald's theorem \cite{Mac}, since it holds in a
symmetrization and is linear in the argument of the operator.
These properties give maps on the Schur functor of shape $(3,3)$
by Proposition~\ref{prop:shapes}. To see this explicitly, polarize
on $S^3 A\otimes S^3 A$. Invariance under $y\mapsto y+sx$ says that
the polarized map vanishes on the image of
\[
 S^4 A\otimes S^2 A\longrightarrow S^3 A\otimes S^3 A,\qquad
                    x^4\otimes y^2\longmapsto x^3\otimes xy^2.
\]
This map is injective by the adjoint calculation of
Lemma~\ref{lem:Pieri} on bidegree $(4,2)$. The quotient has shape
$(3,3)$ by Pieri's rule and maps isomorphically to $W_6$ by
$x^3\otimes y^3\mapsto\chi(x,y)$.

For $q=[x,y]$ the equality
\[
             y\circ[x,q^2]=[x,y\circ q^2]-q^3
\]
shows that $e(u)-\gamma c(u)\in D$ for $u=[\tau(x,y);y]$.
The elements $c(u)$ so obtained span $W_6$. Since
$e(\ker c)\subset D_0\subset D$, the assertion holds on
$\widetilde M$. We may therefore put
\begin{equation}\label{eq:du}
             d_u=\delta_{e(u)-\gamma c(u)}+\widehat\gamma c(u)
                         \qquad(u\in\widetilde M).
\end{equation}
This is a derivation of $\widehat A$ killing $N$ and inducing $[e(u),-]$
on $A$. We write $d_u(a)$ for its value at any lift of $a\in A$.
If $c(u)=0$, then $d_u=\delta_{e(u)}$. At present we have not
proved that $e(u)=0$ implies $d_u=0$.

\subsection{The product rule}
For $b\in A$ we lift $L_b$ on $M$ to an operation $P_b$ on
$\widetilde M$. Choose a formula $g(w,a,b)$ with values in $W_5$
such that
\begin{equation}\label{eq:g}
   \alpha(g(w,a,b))=(L_bL_a-L_{a\circ b})\alpha(w)
               =\tfrac14[[b,\alpha(w)],a].
\end{equation}
This is possible by Lemma~\ref{lem:skew}. To make the choice
compatible with substitution, first use seven independent letters,
five for $w$ and one each for $a,b$. Choose a linear section of
$\alpha$ onto $D_0$ in this multilinear component and average the
section over $\mathfrak S_7$. Apply it to the right side of
\eqref{eq:g}. The result respects the relations in the five positions
of $\mathcal W_5$ and relabeling of the seven positions. Now substitute
arbitrary elements of $A$. This gives a map on $W_5\otimes A\otimes A$
since the relations of this Schur functor are obtained by polarization
from the multilinear ones.

Set
\[
       P_b w=[w;b],\qquad P_b[w;a]=[w;a\circ b]+g(w,a,b).
\]
Then $eP_b=L_b e$. Since $c$ kills the first summand of $\widetilde M$,
\eqref{eq:g} gives
\begin{equation}\label{eq:Ptwo}
           d_{P_bP_a w}=d_{P_{a\circ b}w}-[L_{d_w(b)},L_a]
                                    \qquad(w\in W_5).
\end{equation}

\begin{lem}\label{lem:prod}
For $u\in\widetilde M$ and $a,b\in A$ we have
\begin{equation}\label{eq:drule}
           d_{P_a u}(b)+d_{P_b u}(a)=d_u(a\circ b).
\end{equation}
Moreover, put
\begin{equation}\label{eq:cuterr}
 \mathcal R_u(v,a;b)=
   \big(d_{P_aP_v u}-d_{P_{a\circ v}u}+[L_{d_u(a)},L_v]\big)(b).
\end{equation}
Then $\mathcal R_u(v,a;b)$ belongs to $N$, is skew in $a,b$ and vanishes
if either of these arguments is a product in $A$.
\end{lem}
\begin{proof}
We first prove \eqref{eq:drule} for $u=w\in W_5$. By linearity
and polarization we may take $w=\tau(x,y)$ and $a=b=z$.
In an associative algebra we have
\[
              [a\circ h,b]+[b\circ h,a]=[h,a\circ b].
\]
Hence for $h=e(w)$ the proposed equality holds after expansion.
To check the number of variables here, take $x,y,z$ to be
three free letters before substitution. By Lemma~\ref{lem:six},
\[
         p(w,z)=\tfrac13[s]\chi(x,y+sz).
\]
Thus $e(P_zw)-\gamma p(w,z)$ belongs to $D$ on these same three
letters. Express it as a sum of commutators of total multidegree
$(3,2,1)$ and apply \eqref{eq:inner} to $z$. Together with the last
term in \eqref{eq:du} this gives a Jordan expression for
$d_{P_z w}(z)$. Hence $2d_{P_z w}(z)-d_w(z^2)$ is represented
by a special identity of multidegree $(3,2,2)$ on three letters.
By Glennie's theorem
\cite[Theorem~2]{Gl} it follows from the Jordan identity and
commutativity. This proves \eqref{eq:drule} on $W_5$.

Suppose \eqref{eq:drule} holds for a given $u$ and write
$F(a,b)=d_{P_a u}(b)$ and $\delta=d_u$. In the following computation
write $ab$ for $a\circ b$. We have
$F(a,b)+F(b,a)=\delta(ab)$ and $F(a,-)$ is a derivation. Consequently
\begin{align}
 &F(av,b)+F(bv,a)-F(v,ab)\notag\\
 &\quad=\delta((av)b)+\delta((bv)a)-F(b,av)-F(a,bv)-F(v,ab)\notag\\
 &\quad=(av)\delta(b)+(bv)\delta(a)-v\delta(ab)\notag\\
 &\quad=[L_{\delta(a)},L_v]b+[L_{\delta(b)},L_v]a . \label{eq:pairrule}
\end{align}
In the second equality we used
$F(b,av)=v F(b,a)+a F(b,v)$ and the analogous expansion with
$a,b$ exchanged. This calculation takes place in $\widehat A$ using lifts,
which is legitimate since $N\circ \widehat A=0$ and all the derivations
annihilate $N$. For $u=w\in W_5$, combining \eqref{eq:pairrule}
with \eqref{eq:Ptwo} gives \eqref{eq:drule} for $P_vw$. These
elements and $W_5$ span $\widetilde M$.

Now apply \eqref{eq:drule} to $P_vu$ and subtract \eqref{eq:pairrule}.
This gives $\mathcal R_u(v,a;b)+\mathcal R_u(v,b;a)=0$. For fixed $u,v,a$ the
operator in parentheses in \eqref{eq:cuterr} is a derivation
annihilating $N$. It has image in $N$ by the associative equality
\[
 (L_aL_v-L_{a\circ v})e(u)=\tfrac14[[a,e(u)],v].
\]
Any derivation with image in $N$ vanishes on products, since
$N\circ \widehat A=0$. This proves the assertion for $b$ and hence also
for $a$ by skew symmetry.
\end{proof}

\subsection{Cutting a cyclic word}
We write $\tr$ for the map to $T/[T,T]$. On multilinear words the
map $\partial_i^{\rm cyc}$ moves the letter $x_i$ to the first
position and deletes it. In particular if $h$ does not involve
$x_i$ then
\[
       \partial_i^{\rm cyc}\tr(x_i\circ h)=h.
\]

\begin{prop}\label{prop:factor}
The derivation $d_u$ depends only on $e(u)$. There is a linear map
$h\mapsto\widehat d_h$ from $D+M$ to the derivations of $\widehat A$, equal to
$\delta_h$ on $D$ and satisfying
\begin{equation}\label{eq:Mh}
 \widehat d_{a\circ h}(b)+\widehat d_{b\circ h}(a)
       =\widehat d_h(a\circ b)\qquad(h\in M,\ a,b\in A).
\end{equation}
\end{prop}
\begin{proof}
Let $z\in\ker e$. We show that $d_z=0$. The construction is
homogeneous and commutes with substitution. By polarization we may
take $z$ multilinear and test $d_z$ on a new letter $x_j$.
Indeed the values on all inputs follow by substitution, and $d_z$
kills $N$. Alternatively, $d_z$ takes values in $N$ and hence
vanishes on products.

\emph{A prescribed letter.}
Fix any letter $x_i$ of $z$. We claim that on the letters other
than $x_i,x_j$ there is an element $z'\in\widetilde M$ such that
for some $h_0\in D$ and some $\epsilon_{ij}\in N$,
\begin{equation}\label{eq:cut}
\begin{aligned}
             e(z)&=L_{x_i}e(z')+h_0,\\
         d_z(x_j)&=d_{P_{x_i}z'}(x_j)+\delta_{h_0}(x_j)+\epsilon_{ij},
                   & (i\,j)\epsilon_{ij}&=-\epsilon_{ij}.
\end{aligned}
\end{equation}
Here $h_0$ uses all the letters of $z$. We prove the two equalities
together, keeping the same $h_0$.

Write $c(z)$ as a sum of terms $p(w,t)$, where $t$ is a Jordan tree
containing $x_i$ and $w$ uses the other letters of the term.
To do this first express $c(z)$ by substitutions of six trees into
multilinear elements of $\mathcal W_6$. Before substitution put
the tree containing $x_i$ in the last position by
Lemma~\ref{lem:Pieri}. Now $z-\sum P_t w$ belongs to $\ker c$.
Its value under $e$ belongs to $D_0$ and its derivation is the
inner derivation \eqref{eq:inner} of this value. This gives
the first contribution to $h_0$.

Consider a term $P_tu$, starting with $u=w$. If $t=a\circ v$ and
$x_i$ occurs in $a$, replace $P_tu$ by $P_aP_vu$. With
$h=e(u)$ and $h_1=-[[a,h],v]/4\in D$ the changes are given by
\begin{align*}
 e(P_tu)&=e(P_aP_vu)+h_1,\\
 d_{P_tu}(x_j)&=d_{P_aP_vu}(x_j)+\delta_{h_1}(x_j)-\mathcal R_u(v,a;x_j).
\end{align*}
Indeed $\delta_{h_1}=[L_{d_u(a)},L_v]$. Add $h_1$ to $h_0$.
If $a$ is a product the error is zero by Lemma~\ref{lem:prod}.
Otherwise $a=x_i$ and the error changes sign on interchanging
$x_i,x_j$ since $u,v$ contain neither letter.
Repeat with $a$ in place of $t$ and $P_vu$ in place of $u$.
Only the indicated term is changed at each step. For instance, for
$t=(x_i\circ b)\circ c$ the successive expressions are
\[
       P_{(x_i\circ b)\circ c}w,\qquad
       P_{x_i\circ b}P_cw,\qquad P_{x_i}P_bP_cw .
\]
The first change has zero error and the second contributes
$-\mathcal R_{P_cw}(b,x_i;x_j)$. At both steps we retain the
inner derivation of the corresponding $h_1$.
The procedure ends at $x_i$ and proves \eqref{eq:cut} by addition.

\emph{Alternation.}
Since $e(z)=0$ and $\tr(h_0)=0$, the first line of \eqref{eq:cut}
gives $\tr(x_i\circ e(z'))=0$. Cutting at $x_i$ gives $e(z')=0$
as an equality in $T$, and then $h_0=0$. Thus $d_{z'}$ takes values
in $N$ and kills products. By \eqref{eq:drule},
\[
           d_{P_{x_i}z'}(x_j)+d_{P_{x_j}z'}(x_i)
                                =d_{z'}(x_i\circ x_j)=0 .
\]
The two terms on the left are interchanged by $(i\,j)$, since
$z'$ contains neither letter. The second line of \eqref{eq:cut}
now gives $(i\,j)d_z(x_j)=-d_z(x_j)$.

The element $z'$ can depend on $i$, but $d_z(x_j)$ is fixed
throughout the argument. The transpositions $(i\,j)$ generate the
full symmetric group. Thus $d_z(x_j)$ is alternating in all its
letters. The alternating projection of any multilinear Jordan tree
of degree at least two is zero, since two leaves with the same parent
can be interchanged. The same holds in $\widehat A$, so $d_z(x_j)=0$.

This proves $\ker e\subset\ker(u\mapsto d_u)$.
We may therefore put $\widehat d_{e(u)}=d_u$. If $e(u)\in D$,
then $e(u)\in M\cap D=D_0$ by Lemma~\ref{lem:skew}. Choose
$w\in W_5$ with $\alpha(w)=e(u)$. Since $c(w)=0$, we have
$d_u=d_w=\delta_{e(u)}$. Thus the two maps agree on the
intersection and define a map on $D+M$.
Equation \eqref{eq:Mh} is now \eqref{eq:drule}.
\end{proof}

\subsection{The image of a cycle at the root}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Theorem~\ref{thm:high} and Lemma~\ref{lem:root} we have
surjections
\[
                          S_4\longrightarrow\Delta\longrightarrow N .
\]
We compute their composite on the cycles of Proposition~\ref{prop:red}.
Write such a cycle as
\[
                    z=\sum h\otimes(a\odot b),\qquad h\in D_0 .
\]
Under the identification $T_2=D_0$ write $\bar h$ for the element
of $E_2$ corresponding to $h$. The condition $dz=0$ and
Lemma~\ref{lem:skew} give
\begin{equation}\label{eq:TinD}
            \sum\big((a\circ h)\otimes b+(b\circ h)\otimes a\big)
                                      \in D_0\otimes A.
\end{equation}

In the bar complex of $E$ a representative of the class of $z$ is
\[
                 \sum(\bar h|a|b+\bar h|b|a).
\]
Indeed the last two terms of the boundary cancel by anticommutativity,
and the other terms give $dz$. Lifting $\bar h$ to $F_2$ gives
precisely the differential of a lift of $z$ in \eqref{eq:connect},
so this is the representative for \eqref{eq:Kcoords}.
In $T$ lift $\bar h$ to $h/2$ by Lemma~\ref{lem:D} and average the
three-chain under $\sigma_3$ as in Theorem~\ref{thm:descent}.
Writing $W(k,a)=(k|a-a|k)/2$ for skew $k$, the boundary is
\begin{equation}\label{eq:barend}
 \frac12\sum\left(
 \begin{aligned}
  & W(a\circ h,b)+W(b\circ h,a)-2W(h,a\circ b)\\
  &\hspace{12mm}+\tfrac12\big([h,a]\odot b+[h,b]\odot a\big)
 \end{aligned}
 \right).
\end{equation}
In fact $ha=a\circ h+[h,a]/2$, and the summands on the right
are skew and fixed under reversal, respectively.

For $k=[u,v]\in D$ we may replace $W(k,a)$ modulo
$\partial(A^{\otimes3})$ by
\[
             2\big(u\odot(v\circ a)-v\odot(u\circ a)\big).
\]
To check this, expand the products. Modulo these boundaries
$(uv)|a\equiv u|(va)$, and likewise for all permutations of
$u,v,a$. The two tensors then agree term by term.
Here $4[L_u,L_v]a=4(u\circ(v\circ a)-v\circ(u\circ a))$ in $\widehat A$,
so the new tensor evaluates to $\delta_k(a)/2$.
For sums with $k\in D$ extend linearly. In \eqref{eq:barend}
we apply the replacement to the first two terms \emph{together}
by \eqref{eq:TinD}. The resulting symmetric boundary has both
entries in $A$, as required in \eqref{eq:lift}.

Evaluation of a symmetric tensor $a\odot b$ in $\widehat A$ is
the product of the lifts. On $\ker m$ this is precisely the
composite $\ker m\to\Delta\to N$ by the definition of root splitting.
By Proposition~\ref{prop:factor} the value of the boundary
is
\[
 \frac14\sum\left(
 \begin{aligned}
   &\widehat d_{a\circ h}(b)+\widehat d_{b\circ h}(a)
                               -2\widehat d_h(a\circ b)\\
   &\hspace{12mm}+\widehat d_h(a)\circ b+a\circ\widehat d_h(b)
 \end{aligned}
 \right)=0.
\]
In the last line $\widehat d_h(a)$ is a lift
of $[h,a]$ and hence gives the same product with $b$ as any other
lift. By \eqref{eq:Mh} the first line equals $-\widehat d_h(a\circ b)$
inside the sum. The second line cancels it by the derivation rule.
This proves $N=0$. Lemma~\ref{lem:root} now proves
Theorem~\ref{thm:main}.
\end{proof}

\section{The character of the special Jordan operad}\label{sec:character}

We now prove Theorem~\ref{thm:character} using only
\S\ref{sub:filtration} and Sections~\ref{sec:symbol} and~\ref{sec:inverse}.
Since reversal acts by
$-1$ on $G_2$ and $G_3$, only the layers of length at least four
contribute to the space of missing tetrads.
In \eqref{eq:square}, for $r\ge4$ the left arrow is an isomorphism
by Theorem~\ref{thm:inverse} and the bottom arrow is injective by
Theorem~\ref{thm:embed}. Since the top arrow is onto, we have
\begin{equation}\label{eq:layers}
                  G_r\simeq E_r\simeq U_r\qquad (r\ge4).
\end{equation}
We first compute the Frobenius characteristic of $U_r[n]$. Evaluating
it on each conjugacy class will give the product in \eqref{eq:cycleproduct}.

\subsection{The character of the symbol spaces}\label{sub:char}
As usual $p_i,h_i,e_i$ are power sums, complete and elementary symmetric
functions. Give $p_i$ degree $i$ and a new variable $u$ degree one.
Write $\omega(p_i)=(-1)^{i-1}p_i$. Define
\begin{align}
 w_i&=p_i+(-1)^{i-1}u^i(p_i-u^i),\notag\\
 \Phi(p,u)&=\frac{\sum_{j\ge0}e_j(p)}{1+u}
    \exp\left(\sum_{\substack{l\ge2,\ i\ge1\\d\mid l}}
       \frac{\mu(d)}{il}\,u^{i(l-2)} w_{id}^{\,l/d}\right).       \label{eq:Phi}
\end{align}
The sum is taken in the completion by total degree. Put
$\cH_r(u^j)=h_{r+j}$, extended linearly over the symmetric functions.

\begin{prop}\label{prop:chU}
For $r\ge2$ one has
\begin{equation}\label{eq:charU}
          \ch U_r[n]=\omega\,\cH_r\big([\Phi(p,u)]_{n-r}\big).
\end{equation}
Here the square brackets select homogeneous total degree.
We take the component of negative degree to be zero.
\end{prop}

\begin{proof}
Use \eqref{eq:sectionsD}. The filtration \eqref{eq:Q} is compatible
with taking tensor powers and permutation projections. Its graded
module uses the input $V\oplus\Pi B_0(1)$ over $\cA$.
Taking sections after the indicated twists is exact on the filtration
by the regularity bounds. Thus in the Grothendieck group we may
write $u=[\cO(1)]$, $[B_0]=V-u$. The factor $\cA$ contributes the
exterior series of $B_0$, namely $(\sum e_j)/(1+u)$.
All calculations are made in a fixed ordinary degree with $\dim V$
at least that degree, so we can use symmetric functions throughout.

A permutation cycle of length $i$ on the input has ordinary trace
character $w_i$, as the odd part contributes the sign $(-1)^{i-1}$.
For the multilinear Lie operation of length $l$ the Frobenius
characteristic is $l^{-1}\sum_{d\mid l}\mu(d)p_d^{l/d}$. This is
the Witt formula, also obtained by M\"obius inversion of the symmetric
algebra identity for the PBW filtration of $T$. In a cycle of $i$
identical Lie factors, an internal $d$-cycle gives a cycle of length
$id$ on input slots. Its character is therefore $w_{id}$, with the
sign already included. The twist for this cycle is $u^{i(l-2)}$.
Taking the exponential for the symmetric powers gives
\eqref{eq:Phi}. For each fixed weight $r$ the remaining twist is $r$.
Taking sections sends $u^j$ to $h_{r+j}$ because all the line-bundle
twists used here are nonnegative. Each input $s_i,y_i$ has ordinary
degree one, and $u$ carries one unit of ordinary degree. Equivalently a
summand involving $\Lambda^a B_0$, $q$ inputs and $b'$ choices of
$B_0(1)$ has degree $a+q+b'+\sum(l-2)m_l$ before applying $\cH_r$.
This accounts for the extraction of degree $n-r$.
Transposing back gives \eqref{eq:charU}.
\end{proof}

\subsection{Values on conjugacy classes}\label{sub:cycles}
We use the polynomials $M_i(t)$ and $B_i(t)$ of \eqref{eq:cycleproduct}
to express the contribution of the cycles of length $i$.

\begin{prop}\label{prop:cycles}
For $r\ge2$ and $\lambda\vdash n$ the character of $U_r[n]$ at a
permutation of type $\lambda$ is
\begin{equation}\label{eq:traceU}
      \chi_{U_r[n]}(\lambda)=\varepsilon_\lambda
              [t^{n-r}]\frac{P_\lambda(t)}{1+t}.
\end{equation}
\end{prop}
\begin{proof}
Put
\[
       \Psi(p,t)=\Big(\sum_{a\ge0}h_a(p)\Big)
                     \Phi(tp_1,t^2p_2,\ldots\,;t).
\]
A term $f(p)u^j$ of $\Phi$ with $\deg f=b$ acquires the factor
$t^{b+j}$. If $b+j=n-r$, its contribution in power-sum degree $n$
uses $h_{n-b}=h_{r+j}$. Hence by \eqref{eq:charU}
\[
        \chi_{U_r[n]}(\lambda)=
             \varepsilon_\lambda z_\lambda[p_\lambda t^{n-r}]\Psi(p,t).
\]

Let $W_i$ denote $w_i$ after this substitution. We have
\[
   W_i=t^i(1-(-t)^i)p_i+(-1)^i t^{2i},\qquad
   \frac{(\sum h_a)(\sum t^a e_a)}{1+t}
           =\exp\Big(\sum_{i\ge1}\frac{t^{-i}W_i}{i}\Big).
\]
The prefactor thus supplies exactly the terms with $l=1$ in
\eqref{eq:Phi}. It follows that
\[
  \log\Psi=\sum_{\substack{i,l\ge1\\ d\mid l}}
           \frac{\mu(d)}{il}\,t^{i(l-2)}W_{id}^{\,l/d}.
\]
The terms with $l=1$ have no negative powers of $t$. All sums are
locally finite in the total degree in $p$ and $t$.
At $p=0$ the power $W_{id}^{\,l/d}=(-1)^{il}t^{2il}$ is independent
of $d$, so that only $l=1$ remains and $\Psi(0,t)=1/(1+t)$.

Differentiating with respect to $p_b$ selects $id=b$. Writing $l=dk$
and summing over $k$ gives
\begin{align*}
 b\,\frac{\partial\log\Psi}{\partial p_b}
 &=\sum_{d\mid b}\mu(d)t^{2b-2b/d}
             (1-(-t)^b)\sum_{k\ge1}(t^bW_b)^{k-1}\\
 &=\frac{M_b(t)}{B_b(t)-t^{2b}p_b},
\end{align*}
since $1-t^bW_b=(1-(-t)^b)(B_b(t)-t^{2b}p_b)$.
If $\lambda$ has $m_b$ parts equal to $b$, comparison of coefficients gives
\[
 b(m_b+1)B_b(t)[p_b p_\lambda]\Psi
       =(M_b(t)+bm_b t^{2b})[p_\lambda]\Psi .
\]
Adjoining the part $b$ multiplies $z_\lambda$ by $b(m_b+1)$.
Starting with the empty partition we obtain
$z_\lambda[p_\lambda]\Psi=P_\lambda(t)/(1+t)$, as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:character}]
Reversal on the regular representation $T[n]$ is right multiplication
by a permutation of type $\rho_n$.
The trace of a left permutation composed with reversal counts the
conjugating permutations. It equals $z_{\rho_n}$ on this class and
zero elsewhere. Averaging with the identity gives the first term in
\eqref{eq:chA}.

Reversal acts on $G_r$ by $(-1)^{\binom r2}$, and taking its fixed
space is exact. In positive degree $G_1=A$. By \eqref{eq:layers} the
remaining fixed layers give
\begin{equation}\label{eq:missing}
 \ch (T_+^+/A)[n]=
       \sum_{\substack{4\le r\le n\\ r\equiv0,1\bmod4}}\ch U_r[n].
\end{equation}
For each cycle type, sum \eqref{eq:traceU} using
$\sum_{s\ge0}(t^{4s}+t^{4s+1})=(1+t)/(1-t^4)$.
This proves \eqref{eq:chA}.
\end{proof}

Put $u_{r,n}=\dim U_r[n]$. The specialization of
\eqref{eq:traceU} at the identity gives the recurrence
\begin{equation}\label{eq:recg}
 F_0=\frac1{1+t},\qquad F_{n+1}=\frac{1+nt^2}{1-t+t^2}F_n,\qquad
 u_{r,n}=[t^{n-r}]F_n\quad(r\ge2).
\end{equation}
The dimensions $a_n$ through degree twelve agree with
\cite[Table~1]{MS}.
\begin{center}
\begin{tabular}{@{}r rr rr@{}}
\toprule
$n$ & $a_n$ & \qquad & $n$ & $a_n$\\
\midrule
7&2345&&11&19565150\\
8&19047&&12&236416818\\
9&174015&&13&3088238439\\
10&1761695&&14&43373243368\\
\bottomrule
\end{tabular}
\end{center}

For an $n$-cycle with $n\ge3$ we have $P_{(n)}(t)\equiv1\pmod {t^n}$,
since $2n-2n/d\ge n$ for $d>1$. The first term of \eqref{eq:chA}
contains no $p_n$. Hence the character value is $1$ if $4\mid n$
and $0$ otherwise.

\subsection{A fixed number of generators}
The symbols above also give a criterion for membership in $A$.

\begin{cor}\label{cor:pole}
Let $\theta$ be the substitution \eqref{eq:quant}. For every $l\ge3$,
\[
          \cF_lT=\{w\in T:t^l\theta(w)\in\mathscr U_t\}.
\]
In particular a positive-degree polynomial belongs to $A$ if and only
if it is fixed by reversal and $t^3\theta(w)\in\mathscr U_t$.
\end{cor}
\begin{proof}
The forward inclusion follows from the construction of $\mathscr P$.
If $w$ has filtration length $r>l$, its top symbol has nonzero image
in $(\cP_C)_r$ by \eqref{eq:square}, \eqref{eq:layers}
and Theorem~\ref{thm:embed}. Thus $t^r\theta(w)$ is nonzero
modulo $t$. In positive degree the fixed part of $\cF_3T$ is $A$.
\end{proof}

\begin{cor}\label{cor:rank}
Suppose $d=\dim V\ge4$ and put $P_V=\Sym(V\oplus S^2 V)$,
with generators of degrees one and two. Then
\[
  \cF_d T=T,\qquad
  G_d(V)\simeq\Lambda^d V\otimes P_V
\]
as graded $\GL(V)$-modules. The isomorphism is given by the top exterior
component of a generic Clifford substitution. In particular for $d=4$
the Hilbert series of $T_+^+/A$ is
$z^4(1-z)^{-4}(1-z^2)^{-10}$. In every finite dimension the
Hilbert series of $T_+^+/A$
is a polynomial divided by $(1-z)^d(1-z^2)^{d(d+1)/2}$.
\end{cor}
\begin{proof}
In \eqref{eq:charU} the term with $u^j$ acquires the factor $e_{r+j}$
after transposition back. This vanishes on $V$ for $r+j>d$.
For $r=d$ it leaves only the constant coefficient, and
\[
 \omega\Phi(p,0)=\Big(\sum_{j\ge0}h_j\Big)
              \exp\sum_{i\ge1}\frac{p_i^2+p_{2i}}{2i}
                      =\ch\Sym(V\oplus S^2V)
\]
in stable character notation. This proves the length and character
claims. Each coefficient in $u$ of $\Phi(p,u)/\Phi(p,0)$ is a polynomial
in the power sums. Indeed after removing the constant term of the
exponent, the $l=2$ terms are divisible by $u^i$ and the $l\ge3$
terms by $u^{i(l-2)}$. Only finitely many coefficients are used for
fixed $d$. Thus \eqref{eq:missing} and the Hilbert series of $P_V$
give the asserted denominator. When $d=4$ the sum has only one
term, $G_4\simeq\Lambda^4 V\otimes P_V$. The two generating spaces
of $P_V$ have dimensions four and ten, in degrees one and two,
respectively. For $d\le3$ the quotient vanishes, recovering Cohn's
theorem \cite{Cohn}.

For the explicit isomorphism write $P_V=\kk[s_i,g_{ij}:i\le j]$, with
$g_{ji}=g_{ij}$. Substitute $x_i=s_i+v_i$ in the Clifford algebra
$v_iv_j+v_jv_i=2g_{ij}$ over $P_V$. Ordered square-free words form a
basis, by reordering and the usual action by exterior multiplication
plus contraction on $\Lambda V\otimes P_V$. The image of a Jordan word
is a scalar plus a vector, whose coordinates satisfy \eqref{eq:pair}
specialized to $\{y_i,y_j\}=g_{ij}$ with $s_i,g_{ij}$ central. In this
Poisson specialization the $y_i$ are exterior variables. The component
in exterior degree $d$ kills $\cF_{d-1}T$ and takes a product of $d$
Jordan factors to the wedge of their vector components. Thus the map
on $G_d$ is also the specialization of $U_d$ in \eqref{eq:square}.
Its image is stable under every $g_{ij}$ by multiplication in $U$
by the weight-zero bracket $\{Y_{x_i},Y_{x_j}\}$.

Modulo the ideal of all $g_{ij}$ the vector of a Jordan lift of $f(s)$
is $\mathrm d f$. Given $h(s)$, take a polynomial primitive $f$ in $s_1$
and use the product of this lift with $x_2,\ldots,x_d$. Its top component
is $h(s)y_1\cdots y_d$ modulo that ideal. Homogeneous induction on the
coefficient degree now removes the terms divisible by $g_{ij}$, since
their remaining coefficients have smaller degree. This proves
surjectivity. The character equality proves injectivity.
\end{proof}

% The contents list the numbered sections.
\makeatletter\let\@tocwrite\@gobbletwo\makeatother
\section*{Acknowledgments}
N.L. is supported by the National Natural Science Foundation of China
(No.~12626701), the Beijing Natural Science Foundation (No.~1264053)
and the Fundamental Research Funds for the Central Universities
(No.~JZ2026HGTS0237).

\end{document}